\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,margin=1.1in,top=1.07in,bottom=1.08in,headheight=14pt,headsep=14pt]{geometry}
\usepackage{xcolor}
\definecolor{link}{HTML}{164D60}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,pdfencoding=auto,psdextra]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\B}{\mathcal B}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\avg}{\operatorname{avg}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\eps}{\varepsilon}

\newcommand{\E}{\mathbb E}
\hypersetup{pdftitle={Beyond the Halo Conjecture: Finite Tests and Sharp Differentiation Classes},pdfauthor={Fengyou Sun}}
\title[Finite tests and sharp differentiation classes]{Beyond the Halo Conjecture: Finite Tests and\\\ Sharp Differentiation Classes}
\author{Fengyou Sun}
\date{December 26, 2026}
\subjclass[2020]{Primary 42B25. Secondary 28A15, 46E30}
\keywords{Differentiation basis, Tauberian constant, weak type, centered maximal operator, Lorentz space}
\begin{document}
\begin{abstract}
We characterize native differentiation by invariant
Busemann--Feller density bases using two tests on finite lists
of arbitrary length. Fractional cell weights recover both the
indicator and native costs of each list. For general weights we determine
all limits of finite-list costs. For outer approximation the
extra constraints come from persistent intersections. For centered Euclidean balls, intersections
describe the admissible centers of successful averages of atomic inputs. We bound the
weak $(1,1)$ constant for $N$ atoms by $CN^{2/d}$.
A dimension-free estimate for all inputs is equivalent to a
uniform bound on tests with at most $16(16d^3)^d$ atoms
in dimension $d$. For an exponential halo example the largest
rearrangement-invariant differentiation class on the unit cube
is the exponential heart, the class of inputs with all exponential
moments finite. For $1<p<\infty$ we realize power
halos $t^p$ in dimensions $d\ge2$ by domains with analytic
boundaries and exact rearrangement-invariant differentiation
class $L^{p,1}$. Each construction gives a single input with
unbounded averages at every sufficiently small prescribed diameter.
A separate construction in every dimension gives halo of order
$t(1+\log t)$ and a compactly supported $L\log L$ function
with infinite upper derivative throughout the closed unit cube.
Under translation invariance we characterize possible critical
indicator levels at each diameter and distinguish convergence in
probability over anchors from convergence in mean.
\end{abstract}
\maketitle
\section{The tests and their scope}
A basis assigns a collection of averaging sets to each point.
For an uncentered family $\B$ of bounded nonempty open subsets
of $\R^d$, every point of a member can use that member. This
is the Busemann--Feller convention. Put
\[
 M_{\B}f(x)=\sup_{x\in R\in\B}|R|^{-1}\int_R|f|,
 \quad C_\B(\alpha)=\sup_{0<|E|<\infty}
     \frac{|\{M_\B\ind_E>\alpha\}|}{|E|},
 \quad \Phi(t)=C_\B(1/t)
\]
for $0<\alpha<1$, $t>1$. Set $\Phi(t)=t$ on $[0,1]$.
Testing subsets of one member of relative size decreasing to $1/t$
gives $\Phi(t)\ge t$. Invariance means closure under translations
and positive dilations. A density basis has arbitrarily small members
at each point and differentiates every indicator almost everywhere.
Differentiation means that the averages tend to the function value
as the diameter of members containing the point tends to zero.
The upper derivative is the corresponding limsup of the signed
averages. Subtracting the value at the point gives the upper signed
error. For the upper mean oscillation take the limsup of
$\avg_R|f-f(x)|$ instead. This also bounds the limsup of
$|\avg_R f-f(x)|$.
The native class is given by $\Phi(|f|)\in L^1_{\rm loc}$, with
the indicated normalization even if $\Phi$ is not doubling.

Section~\ref{sec:cent24} treats a different rule. A centered ball
is available only to its center, so this basis fails the
Busemann--Feller condition. The link between the two problems
is the calculation of exceptional sets from finite intersections.
In Section~\ref{art:one} the list consists of averaging sets.
In Section~\ref{sec:cent24} the list consists of input atoms,
and intersections determine the admissible centers. Each
argument uses its own observer rule.

The question of de Guzm\'an \cite{guzman} asks whether an invariant
density basis differentiates its native class. Goel's counterexample
\cite{goel} separates indicator testing from this assertion.
We start with two geometric tests for the ordinary native property
(Theorems~\ref{au:ordinary} and~\ref{new:select}).
For centered balls, Theorems~\ref{xxi:cent} and~\ref{xxi:cut}
bound the sizes of the atomic configurations that need to be
considered in \cite[Problem~1]{Overview}. To construct examples,
Lemmas~\ref{masks} and~\ref{artexp:selection} select weights
controlling union volume and moments simultaneously over scales.
The interval construction gives exponential growth and prescribed
diameter thresholds (Theorems~\ref{artexp:main} and~\ref{art:cut}).
The planar construction yields analytic domains in every
dimension $d\ge2$ (Theorem~\ref{au:analyticmain}).
Section~\ref{log31:sec} treats the logarithmic endpoint.
It uses arrays of intervals with controlled intersections at
several scales to keep the indicator halo small.

Write $\avg_R f=|R|^{-1}\int_R f$. Constants in $\lesssim$ are
independent of lists, scales and levels. They may depend on dimension
and fixed exponents except where stated absolute. A two-sided estimate
is denoted by $\asymp$. Write $Q_d=(0,1)^d$.
A positive gauge is doubling if
$\Phi(2t)\le D\Phi(t)$ for all $t>0$ with a fixed $D$.
Write $-\B=\{-R:R\in\B\}$.

For a measurable $f$ on a probability
space we use $f^*(v)=\inf\{a\ge0:|\{|f|>a\}|\le v\}$, $0<v<1$.
The Lorentz condition $L^{p,1}$ means
$\int_0^1 f^*(v)v^{1/p-1}\,dv<\infty$, equivalently
$p\int_0^\infty|\{|f|>a\}|^{1/p}da<\infty$ by layer integration.
Rearrangement invariance means stability under equality
in distribution of moduli.

We record the arguments used repeatedly below. An open superlevel
of an uncentered operator is the union of the successful open sets.
A countable subcover and continuity from below reduce its measure
to finite lists, even if the original family is uncountable. For oscillation averages take a Borel representative of $f$ and
first replace $f(x)$ by an independent scalar $c$. For each
member $R$ the condition $x\in R$, $\avg_R|f-c|>v$ is open
in $(x,c)$. Taking unions and then substituting $c=f(x)$ proves
measurability even for arbitrary diameter restrictions. Shrinking
upper cutoffs may then run through a sequence. For
balls, or cubes in a fixed frame, greedily retain disjoint members
of a finite list in order of decreasing size. Each discarded member
is in a triple of a retained one. Summing the disjoint integrals proves
weak type $(1,1)$ with constant $3^d$ for Lebesgue measure.
For a positive sublinear maximal operator with weak $(1,1)$ constant
$W$ and $L^\infty$ norm at most one, discard $|f|\le\lambda/2$
and integrate $p\lambda^{p-1}$ against its distribution. This gives
$\|Mf\|_p^p\le 2^p Wp\|f\|_p^p/(p-1)$ for $p>1$.

The cube bound also gives the differentiation fact used below.
On two concentric cubes, restrict $f\in L^1_{\rm loc}$ to the
larger cube and take continuous compactly supported approximants
$u$ in $L^1$. On the smaller cube the limsup of the averages
of $|f-f(x)|$ on shrinking cubes through $x$ is at most
$M_{\rm cube}(f-u)(x)+|f-u|(x)$, by continuity of $u$.
The right side tends to zero in measure by the weak estimate.
Consequently the limsup is zero a.e., also for the dyadic
cubes after discarding their countably many boundary planes.

We use standard facts of measure theory, finite-dimensional
separation and elementary complex analysis. All geometric
and maximal estimates used in the proofs are derived here.

\section{Tests using intersections}\label{art:one}

\smallskip\noindent\emph{The density criterion and a replication argument.}
For an invariant family, finiteness of every indicator constant
gives differentiation of indicators. On a bounded cube approximate
a measurable set in a larger cube in measure by a finite union of
boxes. Its indicator is locally constant off finitely many boundary
planes. At any fixed tolerance the maximal error for the symmetric
difference and the exceptional points in that difference have measure
tending to zero. A countable exhaustion suffices. Finite sums and
uniform approximation of bounded functions by simple functions now
give differentiation of all locally bounded inputs. Applying this
also to $|f|^2$ gives vanishing averages of $|f-f(x)|^2$ a.e.,
and hence vanishing mean oscillation by Cauchy--Schwarz.

For the converse, here is a useful quantitative construction.
Given finitely many witnesses of union $U$ and a bounded nonnegative
input $g$ supported on $U$, contract and translate the configuration strictly
inside $(0,1)^d$, making its union volume $u>0$. For $\eta\in(0,1)$
use $N=\lceil u^{-1}\log(2/\eta)\rceil$ translates modulo one.
Independent uniform translates leave expected uncovered fraction
$(1-u)^N\le\eta/2$, so one choice misses at most $\eta$.
Extend periodically before translating, so witnesses crossing cell
boundaries are actual Euclidean copies. Use the maximum of the
translated nonnegative inputs. For any increasing cost $A$ with
$A(0)=0$ its integral on one period is at most
$Nu\,|U|^{-1}\int_U A(g)$. Compress the period to $1/L$ with
$L$ an arbitrarily large integer, then restrict to $(-1,2)^d$.
The cost is at most
\[
 3^d(1+\log(2/\eta))\,|U|^{-1}\int_U A(g).
\]
In fact the integral on each compressed period cell is
$L^{-d}$ times the original period cost and the restriction
uses $(3L)^d$ such cells. Every witness through the unit cube is
contained in the larger box for $L>\sqrt d$, since its diameter
is at most $\sqrt d/L$. All required witnesses therefore survive,
with diameters at most $\sqrt d/L$, and averages at least the
original ones. If an indicator constant is infinite at a fixed
level, choose lists with arbitrarily small input fraction.
Apply this construction at $\eta=2^{-j}$ with diameters below
$2^{-j}$ and indicator costs below $2^{-j-2}$, $j\ge1$.
The union of the resulting inputs has measure at most $1/4$ but
upper derivative at least the fixed level a.e. in the cube, since
the measure of the tail of the exceptional sets tends to zero.
This contradicts density and proves the criterion.

\subsection{One test for native positivity}
For an invariant density basis take any finite nonempty list of its
actual copies $R_i$. Write $p_J$ for the proportions of its union
occupied by the positive-volume atoms of membership $J$, and
$a_i=\sum_{J\ni i}p_J$.
For $t>1$ set
\[
 m(t)=\inf_{\rm lists}\min_{0\le z_J\le1}
 \left\{\sum_Jp_J z_J:\ \sum_{J\ni i}p_Jz_J\ge a_i/t\quad\forall i\right\}.
\]
Here the index $J$ runs over nonempty membership patterns
of positive measure, and $z_J$ is the portion of the atom used
by the input. Then $\Phi(t)=1/m(t)$. Indeed each prescribed
fraction can be cut from its atom by a half-space $\{x_1<c\}$,
since the volume cut out is continuous in $c$. Mix the fractions
with a vanishing proportion of the whole union for strict tests. The reverse direction follows by finite exhaustion.
Put $\Phi^*(v)=\sup_{t\ge0}(vt-\Phi(t))$. Define
\[
 \mathcal D=\inf_{\rm lists}\sup_{u_i\ge0}
 \left\{\tfrac12\sum_i a_i u_i-
              \sum_Jp_J\Phi^*\Big(\sum_{i\in J}u_i\Big)\right\}.
\]
\begin{theorem}\label{au:ordinary}
For any invariant density basis $\mathcal D$ is the reciprocal of
the best constant in $|\{M_\B g>1/2\}|\le C\int\Phi(g)$ on bounded,
compactly supported nonnegative inputs, with $1/\infty=0$.
It is positive exactly when the basis differentiates its native
class. Positivity forces doubling. If $\mathcal D=0$ and $\Phi$
is doubling, a single compactly supported native input has infinite
upper derivative almost everywhere on the unit cube.
\end{theorem}
\begin{proof}
Fix a list with union $U$ and write $d\sigma=dx/|U|$ on $U$.
Let $D_U$ be the infimum of $\int\Phi(g)d\sigma$ over nonnegative
simple functions with $\int_{R_i}g\,d\sigma>a_i/2$ for every $i$.
Rounding bounded inputs down on a fine mesh preserves finitely many
strict margins and cannot increase the cost, so they give the
same infimum. We have $D_U\ge\max_i a_i/2$ and every displayed
dual value is at most $D_U$ by the definition of $\Phi^*$.

For $0<s<D_U$ consider the vectors
\[
 \left(\left(\int_{R_i}g\,d\sigma-a_i/2\right)_i,\,
                    \int_U\Phi(g)\,d\sigma\right)
\]
of all nonnegative simple $g$. These form a convex set. On each
atom realize the mixture of two value distributions by subdivision
in the desired proportions. This mixes costs exactly even for a
nonconvex gauge. The set misses the open convex set
$\{(b,c): b_i>0,\ c<s\}$. Finite-dimensional separation gives a
nonzero functional with infimum on the attainable vectors at least
its supremum on this open set. Finiteness of the latter forces
the form $vc-\sum_i u_i b_i$ with $v,u_i\ge0$. If $v=0$, testing
the constant two contradicts separation. Normalize $v=1$.
The supremum on the open set is $s$. Infimizing over the
attainable vectors one atom at a time now gives
\[
 s\le\tfrac12\sum_i a_i u_i-
                   \sum_Jp_J\Phi^*\left(\sum_{i\in J}u_i\right).
\]
Indeed the infimum on each atom can be approached by constants.
Let $s\uparrow D_U$. This proves equality with the fixed-list
supremum, without assuming any continuity at one or attainment.

By restriction to finite successful unions and exhaustion in one
direction, and testing the inputs defining $D_U$ in the other,
this proves the best constant assertion. For $\mathcal D>0$ apply
the bound to $t\ind_E$, $t\ge1$, exhausting $E$ by bounded sets.
Strictness gives $\Phi(2t)\le\mathcal D^{-1}\Phi(t)$. Below one
use linearity and boundedness up to two. Thus
$\Phi(ct)\lesssim_c\Phi(t)$ for every fixed $c>0$. Apply the
test to the minimum of $|f|/(2\lambda)$ and $N$, restricted to
$[-N,N]^d$, then let $N\to\infty$. Strict superlevels increase
to the full superlevel, and each cost is bounded by the full cost.
Hence for $\lambda>0$,
\[
 |\{M_\B f>\lambda\}|\le
 \mathcal D^{-1}\int\Phi(|f|/(2\lambda)).
\]
After localization the bounded truncations of $f$
differentiate, while the exceptional measure from their tails at
each fixed tolerance tends to zero by the estimate and integrability
of $\Phi(|f|)$ on the larger cube $Q$. Explicitly, for
$f_N=f\ind_{\{|f|\le N\}}$ the measure of
$\{M_\B((f-f_N)\ind_Q)>\lambda\}$ is bounded by
$C_\lambda\mathcal D^{-1}\int_{Q\cap\{|f|>N\}}\Phi(|f|)$.
At points where $|f(x)|\le N$ and $f_N$ has vanishing mean oscillation, this
superlevel contains every point in the interior of $Q$ where the
upper mean oscillation of $f$ exceeds $\lambda$. Let $N\to\infty$ and
use countably many positive rational tolerances and expanding cubes.

If $\mathcal D=0$, take lists with arbitrarily small $D_U$.
Apply the replication argument of Section~\ref{art:one} to inputs
activating the list. At step $j\ge1$ take $\eta=2^{-j}$, diameters
below $2^{-j}$ and initial normalized cost so small that the
resulting input $g_j$ costs at most $2^{-j}/16$. Their supremum
$g$ costs at most $1/16$. Indeed $\sum_j g_j\le\sum_j\Phi(g_j)$
is finite a.e., so each positive supremum is attained there.
Redefine on a null set. The upper derivative is at least $1/2$
a.e. on the unit cube, whereas $g<1/4$ on a subset of positive
measure. With doubling require instead the same cost bound on
$2j g_j$, possible since iterating doubling gives
$\Phi(2jt)\le D^{\lceil\log_2(2j)\rceil}\Phi(t)$ with doubling
constant $D$.
The supremum of these enlarged inputs has infinite upper derivative
a.e. on the cube.
\end{proof}

Both the gauge and
the obstruction are computed from intersection volumes of all orders
by inclusion and exclusion. Infinite suprema over finite lists are
still needed. No bound on the list size is imposed.

\subsection{A criterion using ordinary overlap counts}

Call differentiation of every native input \emph{ordinary native
positivity}. Here is a version without optimized weights, related to the
covering theorem of \cite{HNR}. We include the argument for the
possibly nonconvex native gauge. Require a finite list to satisfy
$|R_i\setminus\bigcup_{j<i}R_j|>|R_i|/2$ at every step.
Let $U$ be its union, $N_S=\sum_{i\in S}\ind_{R_i}$, and put
\[
 \mathcal O_{\theta,\rho}=\sup_{\rm such\ lists}
 \min_{\substack{S:\ \sum_{i\in S}|R_i|\ge \rho|U|}}
 \frac1{|U|}\int_U\Phi^*(\theta N_S),\qquad \theta>0,\quad 0<\rho<1.
\]
Each integral uses just the volumes of the sets covered exactly
$j$ times, computable from intersections by inclusion and exclusion.

\begin{theorem}\label{new:select}
For every fixed $\rho\in(0,1)$, ordinary native positivity is
equivalent to doubling of $\Phi$ and finiteness of
$\mathcal O_{\theta,\rho}$ for some $\theta>0$.
Thus for a doubling halo, failure is equivalent to the following
obstruction. For every $\theta,K>0$ and $0<\rho<1$ some such
list forces $\int_U\Phi^*(\theta N_S)>K|U|$ on every sublist of
total volume at least $\rho|U|$.
\end{theorem}
\begin{proof}
Suppose $\mathcal D>0$ and fix $0<c<\mathcal D$. On a list as
above take weights giving dual value above $c$. Put
$H=\sum u_i\ind_{R_i}$, $M=\int H$. Then
\[
 2c|U|\le M,\qquad
 \int_U\Phi^*(H)\le M/2-c|U|,\qquad M\le2|U|,
\]
using $\Phi^*(v)\ge v-1$ and $\Phi^*\ge0$.
Since $\sum|R_i|\le2|U|$, discarding $u_i<c/2$ leaves at least
$c|U|$ of $M$. On the retained union $V$ we have
$\int_V H\ge c|U|$. Use $\Phi^*(H)\ge tH-\Phi(t)$ with $t=2/c$
to get $|V|\ge |U|/\Phi(2/c)$. The retained count satisfies
$\int_U\Phi^*((c/2)N_S)\le|U|$.

Remove these indices and repeat on the remaining list, which
inherits the new-volume condition. Each round removes at least
$1/(2\Phi(2/c))$ of the remaining total volume.
After a fixed $m=m(c,\rho,\Phi)$ rounds the combined selection
has total volume at least $\rho|U|$. For its count use convexity
of $\Phi^*$ and average the $m$ separate bounds, inserting zero
counts if necessary. Explicitly, for the disjoint index selections
$S_j$ every union in the successive rounds lies in $U$, so
\[
 \int_U\Phi^*\left(\frac{c}{2m}\sum_{j=1}^m N_{S_j}\right)
 \le \frac1m\sum_{j=1}^m\int_U\Phi^*((c/2)N_{S_j})\le |U|.
\]
This gives the claim at $\theta=c/(2m)$.

Conversely let $\Phi(2t)\le D\Phi(t)$ globally with $D>2$,
enlarging the constant if necessary, and put $b=2/D$. Substituting
$2t$ in the conjugate gives $\Phi^*(bv)\le D^{-1}\Phi^*(v)$.
On any finite successful list at level $1/2$ for $g$, greedily
keep only members having more than half their volume new.
Their union $U$ satisfies $|\bigcup_{\rm original}R_i|\le
C_\B(1/3)|U|$, by testing $\ind_U$. Choose the asserted sublist
of the kept list with cost at most $K|U|$. For every $m\ge1$,
\[
 \tfrac12 b^m\theta\rho|U|
 \le b^m\theta\int gN_S
 \le \int\Phi(g)+D^{-m}K|U|.
\]
Choose $2^m>4K/(\theta\rho)$ and absorb. Exhaust and apply
Theorem~\ref{au:ordinary}.
\end{proof}

\subsection{Evaluating a list by a single approximation}
Fix the original thresholds, gauge and union normalization.
In a bounded box $B$ containing the list put
\[
 \mathcal C(a)=\inf\left\{\int_B\Psi(g):
        \int_B a_i g>\alpha|R_i|\ \text{for every }i\right\}
\]
over nonnegative simple $g$, with empty infimum infinite.
For the indicator test take $\Psi(v)=v$, $\alpha=1/t$ and
$g\le1$. For the native test take $\Psi=\Phi$, $\alpha=1/2$
without a height bound. At $a_i=\ind_{R_i}$ the costs divided by
$|U|$ are the fixed-list minimum for $m(t)$ and $D_U$ respectively,
by the atom and strict-margin arguments above.

\emph{Inner exhaustion.} For $R_{i,j}^-\uparrow R_i$ modulo null
sets the costs decrease to the original cost. Indeed each fixed
competitor keeps its finitely many strict margins eventually by
monotone convergence. One may use dyadic cells with closures inside
the open members.

\emph{Fractional approximation.} On each cell $P$ of a refining
dyadic grid in $B$ use $a_{i,j}=|P\cap R_i|/|P|$. Then
\[
                  \mathcal C(a_{\cdot,j})\downarrow
                          \mathcal C((\ind_{R_i})_i).
\]
On every child of $P$ copy the value distribution of $g$ on $P$
by parallel cuts. This preserves the cost and all test integrals
when passing to the finer weights. Copying instead on every
positive-volume intersection of $P$ with a membership atom,
including the empty pattern, works for the original tests.
Conversely $a_{i,j}\to\ind_{R_i}$ in $L^1$ by continuous
approximation and contractivity of cell averaging. Thus any fixed
simple competitor for the original problem works eventually.
In each cell three values suffice, since the mean and mean cost
form a convex combination of points $(v,\Psi(v))$ in the plane.
With more than three positive coefficients vary them along an
affine dependence until one vanishes, and repeat.

One added coordinate realizes the fractions. Over each $P$
subdivide $(0,1)$ into intervals of lengths $|P\cap A_J|/|P|$
for the membership atoms $A_J$ in $B$. Put $P$ times the interval
for $J$ in each lifted member indexed by $i\in J$. Up to null
boundaries the lifted list has the original atom volumes, hence
the original unrestricted costs. Tests independent of the added
coordinate give precisely the fractional costs.

\emph{Outer approximation.} For $R_{i,j}^+\downarrow R_i$
modulo null sets inside $B$, first bound $g$ by $M\ge1$. Then
the costs increase to the original cost at that bound. Indeed
each outer competitor loses at most
$\epsilon_j=M\max_i|R_{i,j}^+\setminus R_i|$ in each original
test. On each original atom mix its value distribution by
subdivision with a fraction $0<\theta<1$ of the constant one.
This costs at most $\theta|B|$ extra and restores a strict
margin at least $\theta(1-\alpha)\min_i|R_i|-\epsilon_j>0$
for large $j$. Take infima and let $\theta\downarrow0$.
For the native test let $M\to\infty$ last. A diagonal choice
$M_j\to\infty$ with $\epsilon_j\to0$ also works by this argument
and eventual admission of each fixed simple competitor.

\smallskip\noindent\emph{Limits without height control.}
The native cost admits an exact formula even for approximations
that are neither nested nor characteristic functions. Put
$c=\lim_{v\to\infty}\Phi(v)/v$. This limit exists in $[1,\infty]$.
Indeed for $1<s<t$ multiplying feasible indicator fractions by $s/t$
gives $m(t)\le(s/t)m(s)$. Thus $\Phi(v)/v$ is nondecreasing.
In particular $\Phi^*(w)$ is finite for $0\le w<c$ and infinite
for $w>c$.

\begin{proposition}[Limits of weighted lists]\label{cost36:outer}
Put $b_i=\ind_{R_i}$ and $b=(b_i)_{i=1}^N$. For $u\ge0$ in
$\R^N$ set
\[
 F(u)=\tfrac12\sum_i |R_i|u_i-\int_B\Phi^*(u\cdot b).
\]
Let $a_j:B\to[0,1]^N$ be measurable with $a_j\to b$ in $L^1$.
Write $H_j(u)=\|u\cdot a_j\|_\infty$ using essential suprema.
Then $\mathcal C(b)=\max_{u\ge0} F(u)$, and along any subsequence
on which $H_j(u)\to H(u)$ for every $u\ge0$,
\[
     \lim_j\mathcal C(a_j)=\max_{u\ge0,\ H(u)\le c} F(u).
\]
Every subsequence has such a refinement. The costs therefore
converge to $\mathcal C(b)$ precisely when for each possible
$H$ some original maximizer satisfies $H(u)\le c$. This maximizer
may depend on the subsequential limit $H$.
\end{proposition}

\begin{proof}
The $H_j$ are bounded by $\|u\|_1$ and are $1$-Lipschitz in
that norm. Diagonal selection at rational vectors proves the
subsequence assertion. For large $j$ the constant one has
margin at least $|R_i|/4$ in every test. We claim
\[
 \mathcal C(a_j)=\max_{u\ge0}F_j(u),\qquad
 F_j(u)=\tfrac12\sum_i |R_i|u_i-\int_B\Phi^*(u\cdot a_j).
\]
For the separation argument in Theorem~\ref{au:ordinary} use
the closure of the attainable vectors of margins and costs.
This closure is convex. For two simple inputs partition $B$
into finitely many cells on which both are constant and every
weight varies by at most $\epsilon$. Use one input on a prescribed
fraction of each cell and the other on the rest. This mixes
the costs exactly and the margins with errors tending to zero
as $\epsilon\downarrow0$. The open set used in separation still
misses the closure. Strict feasibility again permits normalization.
To compute the conjugate integral optimize pointwise over finite
lists of nonnegative rationals containing zero, selecting the
first maximizer. These choices are simple. Exhaust the rationals
and use monotone convergence. Approximation of each height from
below suffices since $\Phi$ is nondecreasing.

Each $F_j$ is upper semicontinuous by lower semicontinuity of
the nonnegative conjugate and Fatou's lemma. Testing the conjugate
at one gives $F_j(u)\le |B|-\frac14\sum_i|R_i|u_i$. Since
$F_j(0)=0$, all maxima exist in a common compact box. The same
arguments apply to $F$. Along the specified subsequence take a
further one realizing the upper limit, with maximizers $u_j\to u$
and $a_j\to b$ a.e. Finiteness forces $H_j(u_j)\le c$, whence
$H(u)\le c$ by the Lipschitz bound. Fatou gives
$\limsup_j F_j(u_j)\le F(u)$.

Conversely take a constrained maximizer $u$ and $0<\delta<1$.
Then $(1-\delta)H_j(u)$ is eventually bounded by a finite
constant strictly below $c$. The conjugate is continuous and
bounded on the corresponding compact interval, by convexity
and its vanishing on $[0,1]$. Convergence in measure therefore gives
\[
 \lim_j F_j((1-\delta)u)=F((1-\delta)u)
 \ge F(u)-\tfrac\delta2\sum_i |R_i|u_i.
\]
Let $\delta\downarrow0$. This also handles a possibly infinite
value of $\Phi^*(c)$ when $c<\infty$. The constraint set
is closed and contains zero, so the same compact box used for
$F$ gives attainment of the constrained maximum. Its value equals
the unconstrained one exactly when the two maximizing sets
intersect. Applying the subsequence principle in both directions
gives the last assertion.
\end{proof}

\emph{Persistent intersections.} For nested outer sets
$a_{i,j}=\ind_{R^+_{i,j}}$ the extra constraint $H(u)\le c$
is exactly
\[
 \sum_{i\in J}u_i\le c\quad
 \text{whenever }\ J\ne\varnothing\ \text{ and }\
 \Big|\bigcap_{i\in J}R^+_{i,j}\Big|>0\text{ for every }j.
\]
Indeed the essential supremum is the largest such sum over
positive intersections at that stage. Every nonpersistent
intersection vanishes eventually, simultaneously by finiteness.
If all persistent intersections have positive original volume
the constraints are automatic for every original maximizer.

Recovery for every list and every outer approximation holds
exactly when $c=\infty$. For finite $c$ take $N>c$ disjoint
translates of a member rescaled to volume one. Their original
cost is $N/2$ by $\Phi(v)\ge v$ and constants just above $1/2$
on the union. Adjoin a common disjoint shrinking cube of positive
volume and null limiting intersection to every member. The
full index set persists, so the limit is at most $c/2$.
For the interval basis one may take four unit intervals since
$c\le3$. The auxiliary outer sets are evaluated with the original
gauge and need not themselves belong to the basis.

When $c=\infty$ there is also a rate. Put
$e_j=\max_i\|a_{i,j}-b_i\|_1$ and $r=\min_i |R_i|$.
For all large $j$ and every $M>1$,
\[
 |\mathcal C(a_j)-\mathcal C(b)|
 \le\frac{4|B|}{r}\left(Me_j+(|B|+1)\frac{M}{\Phi(M)}\right).
\]
In either direction take competitors of cost at most $|B|+1$
approaching the infimum. Deleting values above $M$ loses at most
$(|B|+1)M/\Phi(M)$ in each constraint by ratio monotonicity.
Changing the weights loses at most $Me_j$ more. Mix with the
constant one as in the proof, choosing the fraction just above
four times the total loss bound divided by $r$. The resulting
strict margins survive a sufficiently fine subdivision. If this
fraction would exceed one, use the trivial error bound $|B|$.

\subsection{A covering consequence}
For completeness we recover the bounded multiplicity conclusion of
\cite[Corollary 1]{HNR} for open sets, which answers
\cite[Problem 2]{Overview}. Strict levels are understood by
approach from below.
Take a nonempty finite family and assume the uncentered
operator has weak $(1,1)$ constant at most $W\ge1$. Greedily keep a member if more than half of it is new.
If $U$ is the kept union, all discarded members have $U$-density
at least half. Hence the original union has volume at most $2W|U|$,
and the sum of kept volumes is at most $2|U|$. On the kept family
linear programming duality on its positive-volume atoms gives
\[
 \max_{\substack{u_i\ge0\\\sum u_i\ind_{R_i}\le1\ {\rm a.e.}}}
 \sum_i u_i|R_i|
 =
 \min_{\substack{g\ge0\\\int_{R_i}g\ge|R_i|\ \forall i}}\int g
 \ \ge\ |U|/W .
\]
Indeed the dual variables are the input masses on the atoms.
For the equality, on the positive atoms let $A$ be the
membership matrix (rows indexed by members, columns by atoms)
and $v_i=|R_i|$. The minimum is that of $\sum z_J$ over
$z\ge0$, $Az\ge v$. To see that the dual attains it, separate
the attainable pairs $(Az-v,\sum z_J)$ from the open orthant
$b>0$, $c<s$ for $s$ below the infimum. A separating functional
has form $\alpha c-u\cdot b$ with $\alpha,u\ge0$ and $\alpha>0$
by taking large positive $z$. After normalization, finiteness
of its infimum forces $A^{\mathsf t}u\le1$, and $u\cdot v\ge s$.
Feasible $u$ lie in a compact cube. Pass to the limit and use the
reverse inequality by multiplication. A minimizing $z$ exists by
compactness of bounded cost sublevels. The last bound in the display
follows by approaching level one from below.
Keep now just the members with $u_i\ge1/(4W)$ in a maximizer.
Their multiplicity is at most $4W$ and their union has volume at
least $|U|/(2W)$ by integrating their weighted sum.
This proves the conclusion with fraction $1/(4W^2)$ of the original
union, with no invariance assumption. The multiplicity bound,
first obtained a.e., holds everywhere for open sets since every
nonempty finite intersection is open and has positive volume.

When the entire invariant family has weak constant $W<\infty$,
we can obtain multiplicity one. Normalize each region $G$ to
measure one.
The union of all $G-G$ has finite measure. Indeed for $y,z\in G$,
$G-z$ contains $y-z$ and an open neighborhood of zero, so its
average of a unit mass on a sufficiently small ball about zero is
one. In particular every point of the union belongs eventually to
$\{M_\B f_j>1/2\}$ for the same sequence
$f_j=\ind_{B(0,1/j)}/|B(0,1/j)|$. Fatou and the weak bound
give measure at most $2W$ for the union. Choose $L$ so the part of this union outside $B(0,L)$
has Lebesgue measure strictly less than $1/2$.
For any $z\in G$ more than half of $G$ lies in $B(z,L)$.
Two such balls must meet, so $\diam G\le2L$. Undo the normalization
to get $(\diam R)^d\lesssim |R|$. Greedy disjoint selection in
decreasing diameter now suffices, since balls of twice the selected
diameters about selected points cover the original finite union.
\section{Centered balls and finite atomic tests}\label{sec:cent24}

The issue for centered Euclidean balls in \cite[Problem~1]{Overview}
is uniformity in the dimension. Write $v_d=|B(0,1)|$, $v_0=1$, and
for a finite positive Borel measure of mass $\|\mu\|>0$ put
\[
 M_c\mu(x)=\sup_{r>0}\frac{\mu(B(x,r))}{v_dr^d},
 \qquad
 W_d(\mu)=\sup_{\lambda>0}
 \frac{\lambda |\{M_c\mu>\lambda\}|}{\|\mu\|}.
\]
For clarity, $B(x,r)$ denotes the open Euclidean ball. Write
$M_u$ for the uncentered ball operator on measures. Since a ball
of radius $r$ containing $x$ lies in $B(x,2r)$,
\[
             M_c\mu\le M_u\mu\le 2^d M_c\mu .
\]
For a unit atom at $0$ and $x\ne0$, the infima of the radii
of admissible balls containing $0$ are $|x|$ and $|x|/2$,
respectively, the latter by taking the midpoint as center.
Thus $M_c\delta_0(x)=1/(v_d|x|^d)$ and
$M_u\delta_0(x)=2^d/(v_d|x|^d)$. Their weak ratios are
$1$ and $2^d$. The corresponding uncentered weak constant on densities is
also at least $2^d$, by the approximation below. Hence a bound
by that constant cannot be uniform in dimension.

There is nevertheless an exact intersection formula.
For $\mu=\sum_{i=1}^N m_i\delta_{y_i}$, $m_i>0$, and $\lambda>0$,
set $r_J=(\sum_{i\in J}m_i/(\lambda v_d))^{1/d}$ for
$\varnothing\ne J\subset\{1,\ldots,N\}$. Then
\[
 \{M_c\mu>\lambda\}
     =\bigcup_{J\ne\varnothing}\ \bigcap_{i\in J}B(y_i,r_J).
\]
A successful ball of radius $r$ contains a set $J$ of atoms
with $r<r_J$. Conversely, any center in the intersection admits
a radius strictly between $\max_{i\in J}|x-y_i|$ and $r_J$.
This formula counts only centers. It uses no uncentered
covering criterion.

Let $W_d$ be the supremum for integrable densities and $W_{d,N}$
the supremum for measures on at most $N$ points. For $W_{d,N}$ repetitions are allowed and equal locations may
be merged. Then
$1=W_{d,1}\le W_{d,N}\le W_d=\sup_n W_{d,n}\le3^d$.
The last bound follows by choosing disjoint witnesses in decreasing
radius order from a finite cover of a compact subset of the halo.
Their triples cover that subset. For the discrete reduction
(cf.\ \cite{vxx:disc}), convolve atoms with a smooth probability
approximation to the identity. Conversely, approximate any finite
measure by moving its mass on small cubes to points of its support,
on growing bounded regions, placing the tail at one support point.
Both approximations preserve mass and converge weakly. Every strict
lower bound on the mass of a fixed open ball persists eventually,
by continuous approximation from below. This applies to every
fixed witnessing ball for either observer rule. For example, approximate
the indicator of a ball by the minimum of one and $n$ times the
distance to its complement, and then let $n$ increase. All strict
superlevels are open by the same lower semicontinuity in the center.
Fatou's lemma now applies,
also for the strict mass restrictions below. Rational radii suffice
by enlarging strict witnesses slightly. Thus $W_{d,N}$ uses only
finitely many atoms per test, although their masses and locations
are continuous parameters.

We will also use differentiation by cubes. For cubes with sides
parallel to the axes, the same selection by decreasing side
length gives weak constant $3^d$ for Lebesgue densities.
Half-open dyadic witnesses may be enlarged slightly to open
cubes without losing a strict inequality. For a locally integrable
function on a fixed bounded cube first truncate in space to a
larger cube, then approximate in $L^1$ by continuous functions
of compact support. For each approximation the upper mean
oscillation is at most the maximal function of the absolute
error plus the pointwise absolute error. The weak bound and
Chebyshev's inequality make the measure above each fixed positive
tolerance tend to zero. Exhaustion proves the assertion for
arbitrary shrinking cubes in this frame, in particular for dyadic
cubes. This also supplies differentiation for bounded derivatives
when passing to mollifications below.

\begin{theorem}\label{xxi:cent}
Uniformly in $d,N\ge1$ one has $W_{d,N}\lesssim N^{2/d}$.
More precisely, for $d\ge3$ and normalized atom masses $p_i$,
\[
 W_d(\mu)\le\min\left\{
 \left(\sum_i p_i^{1-2/d}\right)^{d/(d-2)},
 \ \frac d{d-2}\left(\frac{(d-2)N}{2}\right)^{2/d}\right\}.
\]
For any finite positive input measure let $E_\delta$ consist of observers with
a successful ball at level $\lambda$ containing more than
$\delta\|\mu\|$ mass, $0<\delta<1$. Then
\[
 \lambda|E_\delta|\le C_d\delta^{-2/d}\|\mu\|,\qquad
 C_d=1+O(\log d/d)\quad(d\to\infty).
\]
For $d\ge3$ one may take
\[
 C_d=\frac d{d-2}\left(\frac{d-2}{2}\right)^{2/d}\le2 .
\]
This includes successes with radius at least
$(\delta\|\mu\|/(\lambda v_d))^{1/d}$.
\end{theorem}

\begin{proof}
Take $d\ge3$. We give the potential estimate with its dimensional
constant. Put $q=d/(d-1)$. For nonnegative compactly supported
Lipschitz $g$ we first show
\begin{equation}\label{c24:sob}
 d v_d^{1/d}\|g\|_q\le\int|\nabla g|.
\end{equation}
Choose a cube containing the support in its interior. On that cube
normalize $g^q+\epsilon$ to a probability density $a$ and let $b$
be the uniform probability density on $B(0,1)$. Define $T_i$ in
order by matching the conditional distribution function of $x_i$
given $x_1,\ldots,x_{i-1}$ under $a$ with that of $T_i$ given
$T_1,\ldots,T_{i-1}$ under $b$. Explicitly, each conditional density
is the marginal on the first $i$ coordinates divided by that on
the first $i-1$, starting with denominator one. The densities are
continuous and positive on the interiors of their intervals,
so the match is unique and measurable there (the inverse can
be defined using rational thresholds), and
$\partial_i T_i=a_i(x_i\mid x_{<i})/b_i(T_i\mid T_{<i})$.
For fixed earlier coordinates, $T_i$ is locally continuously
differentiable in $x_i$ in the interior, so integration against
$g$ has no endpoint term since $g$ vanishes near the cube boundary.
Fubini applies to the bounded terms $T_i\partial_i g$ and
Tonelli to $g\partial_iT_i\ge0$, so the slice identities integrate
without joint differentiability of $T$. The product of the diagonal derivatives telescopes to $v_d a(x)$, and $|T|\le1$.
The arithmetic--geometric mean inequality and integration by parts
in each single variable give
\[
 d v_d^{1/d}\int g a^{1/d}
 \le \sum_i\int g\,\partial_iT_i
 =-\int T\cdot\nabla g\le\int|\nabla g|.
\]
For $g\ne0$, dominated convergence as $\epsilon\downarrow0$ gives
$\int g a^{1/d}\to(\int g^q)^{1-1/d}=\|g\|_q$,
proving \eqref{c24:sob}.

For positive weights $a_i$ of sum $m$ write
$P_R(x)=\sum_i a_i(|x-y_i|^{2-d}-R^{2-d})_+$, allowing
$R=\infty$ with $P=P_\infty$. Radial integration about each pole
gives, for the preceding test functions,
\begin{equation}\label{c24:flux}
 \int\nabla g\cdot\nabla P_R
 =(d-2)\sum_i a_i\int_{S^{d-1}}
 [g(y_i)-g(y_i+R\omega)]\,dS(\omega)
 \le d(d-2)v_d m\|g\|_\infty .
\end{equation}
Here $dS$ is surface measure of total mass $d\,v_d$, and the outer
value is zero at infinity. Indeed the radial derivative
of the kernel on $0<t<R$ is $(2-d)t^{1-d}$, cancelling the polar
Jacobian. This computation for smooth tests passes to Lipschitz
tests as follows. By absolute continuity on coordinate lines,
integration by parts identifies each derivative of a smooth
mollification with the mollification of the corresponding
bounded a.e.\ partial derivative. Use nonnegative probability
kernels supported in $B(0,\eps)$ and bounded by $C\eps^{-d}$.
The functions converge uniformly with common compact support,
and the gradients are uniformly bounded and converge a.e.\ by
cube differentiation. Since $\nabla P_R$ is locally integrable,
dominated convergence gives \eqref{c24:flux}.

Put $F(t)=|\{P>t\}|$ and use
$g=\min(1,(P-t)_+/h)$ for $t,h>0$. This is constant near the poles, is Lipschitz and has compact support.
Its gradient is $\nabla P/h$ on $t<P<t+h$ and zero elsewhere
almost everywhere, since a Lipschitz function has zero gradient
a.e.\ on each fixed level set, by differentiation at density points
of its coordinate slices and Fubini.
Thus $\int|\nabla g|^2=h^{-1}\int\nabla g\cdot\nabla P$.
For later use, if $R<\infty$ and $a>0$ then $g_a=\min(P_R,a)$
is likewise compactly supported and Lipschitz, with
$\int|\nabla g_a|^2=\int\nabla g_a\cdot\nabla P_R$. Indeed
the caps are constant in small neighborhoods of the finitely
many poles and have bounded slopes elsewhere. Returning to the
band test $g$, by \eqref{c24:sob},
Cauchy--Schwarz on this band and \eqref{c24:flux},
\[
 d^2v_d^{2/d} F(t+h)^{2-2/d}
 \le [F(t)-F(t+h)]\int|\nabla g|^2
 \le [F(t)-F(t+h)]d(d-2)v_d m/h .
\]
For $\nu=(d-2)/d$ we obtain
\[
 \frac{F(t+h)^{-\nu}-F(t)^{-\nu}}h
 \ge \frac{\nu[F(t)-F(t+h)]}{h F(t)^{1+\nu}}
 \ge \frac{v_d^{-\nu}}m
      \left(\frac{F(t+h)}{F(t)}\right)^{1+\nu}.
\]
Integrate over $0<s\le t\le T$ and send $h\downarrow0$.
Since $F$ is finite, positive and right continuous on $(0,\infty)$,
the left integral tends to $F(T)^{-\nu}-F(s)^{-\nu}$ by cancellation
of the common interval. The last integral tends to
$(T-s)v_d^{-\nu}/m$ by dominated convergence. Now $F(0+)=\infty$
by positivity of $P$. Thus $F(T)\le v_d(m/T)^{1/\nu}$.

Divide the input by its mass and multiply lengths by
$(\lambda v_d/\|\mu\|)^{1/d}$. Now the level is $1/v_d$ and
the desired ratio is the halo volume divided by $v_d$. At a
successful point $\sum_i p_i|x-y_i|^{-d}>1$. Taking the power
$\nu$ and using subadditivity gives $P>1$ with $a_i=p_i^\nu$.
This proves the first bound. With $a_i=p_i$, a successful ball of
mass $u>w^d$ and radius $w$ gives $P\ge u w^{2-d}>w^2$.
Removing the $N$ balls of radius $\rho$ about the poles therefore
bounds the ratio by $N\rho^d+\rho^{-2/\nu}$. Take
$\rho^{d^2/(d-2)}=2/((d-2)N)$ for the second bound.

A refinement uses the distribution of the individual masses.
In the normalized units remove $\Omega=\bigcup_i B(y_i,\rho_i)$
with arbitrary $\rho_i>0$. Outside $\Omega$, each pole in a
successful ball satisfies $\rho_i\le |x-y_i|<w$. Thus
$\sum_i p_i\rho_i^{-2}|x-y_i|^{2-d}>1$, and the ratio is at most
\[
   |\Omega|/v_d+\Big(\sum_i p_i\rho_i^{-2}\Big)^{1/\nu}.
\]
Set $T=\sum_i p_i^{d/(d+2)}$ and
$\rho_i=s p_i^{1/(d+2)}$. Minimizing
$Ts^d+(Ts^{-2})^{1/\nu}$ in $s>0$ gives
\begin{equation}\label{mass25}
 W_d(\mu)\le\frac d{d-2}\left(\frac{d-2}{2}\right)^{2/d}
                   T^{(d+2)/d}.
\end{equation}
Indeed differentiating with respect to $\log s$ shows that
at the minimum the first term is $2/(d-2)$ times the second.
Solving gives $s^{d^2/(d-2)}=2T^{2/(d-2)}/(d-2)$. Concavity gives $T\le N^{2/(d+2)}$. The estimate applies
to countably many atoms by applying it to finite partial measures
and passing to the limit. At each fixed level the strict superlevels
increase to the full superlevel and the normalizing masses converge.

For $E_\delta$ a successful ball with $u>\delta$ has
$P\ge u w^{2-d}>u^{2/d}$. This already gives the bound
$\delta^{-2/(d-2)}$ for the normalized ratio. To obtain the
better exponent, split the possible radii at $\rho>0$.
Keep the normalized units and write $\sigma$ for the normalized
atomic probability. If $w<\rho$, then
$\sigma(B(x,\rho))>\delta$. Since
\[
     \int_{\R^d}\sigma(B(x,\rho))\,dx=v_d\rho^d
\]
by Fubini, these observers cost at most $v_d\rho^d/\delta$.
If $w\ge\rho$, then $P>w^2\ge\rho^2$. Thus
\[
 \frac{|E_\delta|}{v_d}
 \le \frac{\rho^d}{\delta}+\rho^{-2/\nu}.
\]
The earlier minimization with $N$ replaced by $1/\delta$ gives
$C_d\delta^{-2/d}$. For $a=2/d$, the constant equals
$a^{-a}(1-a)^{-(1-a)}$. Its logarithm is maximized at $a=1/2$
and is $O(\log d/d)$ as $d\to\infty$.

Both estimates pass to any finite positive measure by the
mass-preserving approximation above. Each fixed successful open
ball satisfies two strict mass inequalities, and hence satisfies
both for all sufficiently late approximants. Apply Fatou's lemma
to the sets of observers and undo the change of scale.
For $d=1,2$ use the elementary $3^d$ bound.
\end{proof}

\begin{corollary}[Local covers of the support]\label{xxi:cent-support}
Suppose the closed support $S$ admits a cover of each
$S\cap B(q,R)$, $q\in S$, by at most $B^d(R/r)^{(1-\eta)d}$
balls of radius $r$ whenever $0<r<R$, with $B\ge1$ and
$0<\eta<1$. Then $W_d(\mu)\lesssim_{B,\eta}1$.
\end{corollary}
\begin{proof}
Use finite atomic approximations in $S$ in the normalized units
above, with $d\ge3$. First take any sublist with mass $m$,
$P_{4r}$ with its original weights and $g=\min(r^2/2,P_{4r})$.
By \eqref{c24:flux}, $\|\nabla g\|_2^2\le d^2v_dm r^2/2$.
We claim that
\begin{equation}\label{c24:ann}
 |\{P_{4r}\ge r^2/2\}|\lesssim_{B,\eta}v_dm .
\end{equation}
Put $M=(256\sqrt e B)^{1/\eta}$, $L=Mr$, and let $K$ be the Gaussian
density of covariance $(L^2/d)I$. On the union $\Omega$ of the
$4r$-balls about the sublist, $g$ is supported up to its boundary.
For every $x$, the portion of $\Omega$ in $B(x,4L)$ is covered by
$B^d(11M)^{(1-\eta)d}$ balls of radius $5r$, since all contributing
poles lie within $11L$ of any one of them. Thus
\[
 \|K*\ind_\Omega\|_\infty\le
 B^d(11M)^{(1-\eta)d}(5\sqrt e/M)^d+2^{d/2}e^{-4d}\le 2^{-d}.
\]
Here $v_d\|K\|_\infty\le(\sqrt e/L)^d$ by integrating $K$ on
$B(0,L)$, and the tail uses the Gaussian mean $2^{d/2}$ of
$\exp(d|x|^2/(4L^2))$. By symmetry and $2ab\le a^2+b^2$ on
$\Omega\times\Omega$, then the Gaussian convolution identity,
\[
 2^{-d}\ge\frac{\langle K*g,g\rangle}{\|g\|_2^2}
 \ge\exp\left(-\frac{L^2\|\nabla g\|_2^2}{2d\|g\|_2^2}\right)
 \quad(g\ne0).
\]
To see the second inequality, put $K_t$ equal to the centered
Gaussian density of covariance $tI$ and set
$D(t)=\langle K_t*g,g\rangle$ with $D(0)=\|g\|_2^2$.
Completing the square gives $K_s*K_t=K_{s+t}$, so
$D(t/2)^2\le D(0)D(t)$ by Cauchy--Schwarz. For a standard
Gaussian vector $Z$, integration along line segments and
Cauchy--Schwarz give
\[
 2(D(0)-D(t))
 =\E\|g(\cdot+\sqrt t Z)-g\|_2^2
 \le t\,\E\|Z\cdot\nabla g\|_2^2=t\|\nabla g\|_2^2 .
\]
For smooth tests the line integral uses the ordinary chain rule
and translation invariance of the $L^2$ norm. For Lipschitz tests
use the mollifications above, which converge in $L^2$ together
with their gradients. The left side passes to the limit since
Gaussian convolution contracts $L^2$ by Jensen's inequality.
Iterate the preceding halving inequality to obtain
$D(t)/D(0)\ge[D(t/2^k)/D(0)]^{2^k}$ and let $k\to\infty$.
Take $t=L^2/d$. This gives $\|g\|_2^2\lesssim M^2r^4 v_dm$,
proving \eqref{c24:ann}.

For each pole set $R_y=\sup\{t:\mu(B(y,2t))>t^d\}$.
These numbers are positive and at most one. For each admissible
$t$ the open ball $B(y,2R_y)$ already contains $B(y,2t)$.
Taking the supremum gives $\mu(B(y,2R_y))\ge R_y^d$ without
assuming that the strict inequality holds at $R_y$. Select disjoint balls
$B(q,2R_q)$ greedily in decreasing order. Then $\sum_q R_q^d\le1$
and each $y$ has a selected $q$ with $R_y\le R_q$ and
$|y-q|<4R_q$. Remove all $B(y,\sigma R_y)$,
$\sigma=(10B)^{-1/\eta}$. Covering $S\cap B(q,4R_q)$ at
resolution $\sigma R_q$ shows that the cost divided by $v_d$ is
at most $B^d(4/\sigma)^{(1-\eta)d}(2\sigma)^d\sum_qR_q^d\le1$.
For every remaining witness $B(x,w)$ each pole inside satisfies
$\sigma R_y\le |x-y|<w\le R_y$, since $B(x,w)\subset B(y,2w)$.
For $r\le w<2r$, $r$ dyadic, retain just $r\le R_y<2r/\sigma$.
Then $P_{4r}(x)>w^d(w^{2-d}-(4r)^{2-d})\ge r^2/2$.
Each pole is retained at most $2+\log_2(1/\sigma)$ times, so
summing \eqref{c24:ann} proves the claim.
\end{proof}

\begin{theorem}[Finite test]\label{xxi:cut}
For each integer $m\ge1$ set $L=4d^{5/2}$, $A=L^{1/m}$,
$J=\lceil16(4\sqrt d\,A)^d\rceil$. Then
\[
 W_{d,J}\le W_d\le 2e^2+64m W_{d,J}.
\]
\end{theorem}
\begin{proof}
We first localize in space, then in radius
(cf.\ \cite{vxx:local}). For radii in $[1,A]$ put
$R=4\sqrt d\,A$. Given an observer $x$, choose $z$ uniformly
in $B(x,R)$. Each $y\in B(x,A)$ misses $B(z,R)$ with probability
at most $|x-y|v_{d-1}/(Rv_d)\le1/4$, by slicing the two balls
parallel to their displacement. Indeed $v_d/v_{d-1}\ge1/\sqrt d$
by integrating $(1-s^2)^{(d-1)/2}$ on $|s|\le1/\sqrt d$
and using $(1-1/d)^{d-1}\ge e^{-1}$ for $d\ge2$.
Hence at least half of any fixed witness mass remains with
probability at least $1/2$, by Markov's inequality.

For fixed $z$ restrict the measure to $B(z,R)$, of mass $b$, and
let $E_z$ be the successful observers there at level $\lambda/2$
for this restriction and radius range. Then
$|E_z|\le8W_{d,J}b/\lambda$, immediately if $b=0$ or
$b\ge\lambda v_dR^d$, since $E_z\subset B(z,R)$ and $W_{d,J}\ge1$.
Otherwise each such witness has relative
mass $p>1/(2R^d)$. Its count in $J$ independent samples of the
restriction, normalized to a probability, has mean $Jp>8$
and variance at most $Jp$. With probability at least $1/2$ the
empirical measure of total mass $b$ retains at least half the
witness mass, thus succeeds at level $\lambda/4$. Integrating
gives the claimed bound. For the original set $E$ at level
$\lambda$, Tonelli now gives
\[
 \tfrac12v_dR^d|E|\le\int|E_z|\,dz
 \le (8W_{d,J}/\lambda)v_dR^d\|\mu\|.
\]
Countably many dense radii including the endpoints give joint
measurability. For the upper endpoint use radii increasing to it,
and for the lower endpoint use strictness or include it explicitly.
All probability estimates use a fixed witness at
each point and require no measurable selection. Scaling and taking
$m$ successive ranges of ratio $A$ give constant $16mW_{d,J}$
on $[L^j,L^{j+1})$ for every integer $j$.

For $0\le f\in L^1$ take maximal dyadic cubes with average above
$\lambda/(2e)$. They exist by integrability and off their union
$f\le\lambda/(2e)$ almost everywhere by differentiation.
Discard their closed concentric dilates by $1+1/d$, at cost
at most $2e^2\|f\|_1/\lambda$. At a remaining successful point
$x$ with radius $w$, each high cube meeting $B(x,w)$ has side
$\ell<2dw$. Those of side $\ell\le w/(2d\sqrt d)$ have parents
contained in $B(x,(1+1/d)w)$ by the diameter bound. The maximal
such parents are disjoint up to boundaries and have average at most
$\lambda/(2e)$ by maximality of their high children. They cover
all the small high cubes meeting $B(x,w)$, since the parent
sizes have a dyadic upper bound. Let $V$ be their union and
$V_{\rm big}$ the union of the remaining high cubes meeting $B(x,w)$.
The bound off the high cubes gives
\[
 \int_{B(x,w)\setminus V_{\rm big}}f
 \le \int_V f+\int_{B(x,w)\setminus(V_{\rm big}\cup V)}f
 \le \frac{\lambda}{2e}|B(x,(1+1/d)w)|
 \le \frac\lambda2 |B(x,w)|.
\] Thus the high
cubes with $w/(2d\sqrt d)<\ell<2dw$ supply more than half the
required integral.

For $L^j\le w<L^{j+1}$ use $f_j$ equal to $f$ restricted to
the maximal high cubes with
$L^j/(2d\sqrt d)<\ell<2dL^{j+1}$. Each cube occurs at most
twice since the endpoint ratio is $L^2$. Apply the range bound
at level $\lambda/2$ to $f_j$ and sum using
$\sum_j\|f_j\|_1\le2\|f\|_1$. This gives the asserted constant.
\end{proof}

For every fixed $\epsilon>0$, choosing $m>5/(2\epsilon)$ shows
that Problem~1 is equivalent to uniform boundedness of
$W_{d,\lceil d^{(1/2+\epsilon)d}\rceil}$, since this cutoff
exceeds $J$ for all large $d$. Theorem~\ref{xxi:cent} controls
$N\le B^d$ for each fixed $B$. The gap is the range with
$N^{1/d}\to\infty$ below the sufficient cutoff. For any fixed
$B>1$, observers with a witness carrying more than $B^{-d}$ of
the mass can be discarded at uniformly bounded cost.

For a general dimension-dependent estimate see \cite{SScenter}.
The remaining sections return to the Busemann--Feller convention.

\section{Selection for perforated sets}\label{sec:masks}
We construct sets for two different examples. For the planar example
the observation set is slightly larger than the set used for
integration. This permits narrow connecting strips as in the grid
construction of \cite{goel}. The one-dimensional variant will
permit the addition of a short interval instead.
A copy is given by $T(y)=u_T+L_Ty$, $L_T>0$. Write $F^T=F\circ T^{-1}$.

Fix $1<p<\infty$. Write $b=3/2$, $q=p/(p-1)$ and fix an integer $n>q$. Put
$w_a=b^{-qa}$ and choose dyadic rationals $l_a$ within one percent
of $\sqrt{w_a}$, with $l_0=1$. In the unit square $Q$ take the
annuli $I_a=(0,l_a)^2\setminus[0,l_{a+1}]^2$, $0\le a<m$,
and $I_m=(0,l_m)^2$. Boundary sets of area zero do not affect
integrals. Each annulus is a union up to boundaries of at most two
rectangles with both sides comparable to $l_a$, with constants
depending on $p$.

For future reference,
$l_{a+1}/l_a\le(1.01/0.99)b^{-1/2}<0.85$, and these ratios
are bounded below by a positive constant depending on $p$.

\begin{lemma}\label{masks}
For $m\ge1$ there are finite unions $R_m$ of open grid squares
and connected open sets $R_m\subset\Omega_m\subset Q$ with
$|\Omega_m\setminus R_m|\le b^{-mq}$. In an initial grid of mesh
$\rho_0<l_m/1000$ respecting all bands, each square $P$ in band
$a$ satisfies $|P\cap R_m|\asymp b^{a-m}|P|$. Write
$F_{m,a}=b^{m-a}\ind_{R_m\cap I_a}$, zero for $a>m$.
Use the stage and the map together as a label. Repetitions of
a label may be consolidated and its weight split afterwards.
For every nonempty finite list of maps with stages $m_T$ put
$U=\bigcup_T T\Omega_{m_T}$. There are nonnegative weights
$\omega_T$, the same for all $a$, such that
\[
 \sum_T\omega_T L_T^2=|U|,\qquad H_a=\sum_T\omega_TF_{m_T,a}^T,
 \qquad \int H_a+\int H_a^n\lesssim w_a|U|.
\]
\end{lemma}
\begin{proof}
\emph{Grids.}
Every construction parameter below may depend on the stage and on
$p,n$. The implicit constants in the conclusion depend only on $p,n$.
At stage $m\ge1$ start with a dyadic square grid of mesh
$\rho_0<l_m/1000$ respecting all these edges. Make $m$ successive
dyadic refinements of meshes $\rho_j$, pairing horizontally adjacent
children in each row of each parent. Choose pairs independently, including in deleted parents.
In detail, the bits in each pair are $(1,0),(0,1),(1,1)$ with
equal probabilities, the normalized field in each child being $b$
times its bit. Write $X_j$ for the bit field of step $j$ of this
stage, with half-open cells for bookkeeping. Use just the first
$d_a=m-a$ tests on $I_a$. Write $R_m$ for the union of the open
terminal squares whose tested bits all equal one, taking the whole
initial cells when $d_a=0$. In particular
\[
 F_{m,a}=\ind_{I_a}\prod_{j=1}^{d_a} b X_j \quad\text{a.e.}
\]
Require the marked fraction in every parent at step $j$ to lie
between $b^{-1}(1-2^{-j-2})$ and $b^{-1}(1+2^{-j-2})$.
Multiplying the later bounds, in each surviving
square $P$ of depth $k\le d_a$ in $I_a$ this gives
$\int_P F_{m,a}\asymp b^k|P|$. Hence $|R_m|\asymp b^{-m}$ and
$|R_m\cap I_a|\asymp b^{-m}b^a w_a$.

Include in a closed set $\Gamma_m$ all edges of the initial grid
and all child edges at each tested step inside each surviving
parent, whether or not the child survives. Put
\[
 \tau=(1+\textstyle\sum_{j=1}^m b^j)^{-1},\quad N=\lceil1/\tau\rceil,
 \quad \lambda=\tau/(10^4Nm),\quad r_j=\lambda\rho_j .
\]
Enlarge $R_m$ to $\Omega_m$ by adding the open $\zeta$-neighborhood
of $\Gamma_m$ inside $Q$, with $\zeta<r_m$ chosen so
\[
 |\Omega_m\setminus R_m|\le b^{-mq}.
\]
This is possible after the meshes are fixed, since $\Gamma_m$
is a finite union of segments. Its grid is connected by induction since each new line in a parent
meets its boundary.
The neighborhoods inside $Q$ of incident segments meet even at
a boundary vertex, since the ball about that vertex meets $Q$.
Every terminal square meets the neighborhood of an edge. Thus
$\Omega_m$ is open and connected. All parameters $\rho_j,r_j,\tau,
N,\lambda,\zeta$ in this construction are local to stage $m$.

\smallskip\noindent\emph{Simultaneous requirements.}
Choose grids and bits successively in lexicographic order of
$(m,j)$. Write
$d(T,S)=\max(\|u_T-u_S\|_\infty,|L_T-L_S|)/\max(L_T,L_S)$.
At step $(m,j)$ put $\sigma=\rho_{j-1}$. Impose the following
requirements.

\emph{Products.} Take up to $n$ positions, each with the indicator
of a band in its own image square and any subset of the factors
already chosen for that stage, pulled back by the inverse map.
This allows arbitrary stages, including future ones, for which
only the band is available. Insert the current normalized bit
$(bX_j)^T$ in a nonempty subset of stage-$m$ positions with pairwise
distances at least $\lambda\sigma/16$. The product integral changes
in absolute value by at most
\[
             2^{-m-j}\sigma^2 L_*^2 ,
\]
where $L_*$ is the largest scale receiving the insertion.

\emph{Stopping.} On $[0,3]^2$ use every list of at most $N$ maps
in $[0,1]^2\times[1,2]$. For $T^{-1}z\in I_a$ initialize its weight
at $2000\tau b^a$, zero outside. Stop permanently at total at least
one. At each live step $j$ discard completed positions $d_a<j$.
Group the others by the child $i$ containing $T^{-1}z$ in the
common grid on $Q$. If $A_i$ is the incoming weight of this group,
multiply every weight in it by $bX_j(i)(1+A_i/64)$. After
initialization and after each step record $\psi(\min(1,t))$,
where $t$ is the total and $\psi(t)=t-t^2/8$. A stopped record
stays at $\psi(1)$, and zero weights remain zero.
Require the integral of the record to increase by at most $\tau/m$
per step. These tests are imposed on each prefix of the construction
as its last grid is chosen.

\emph{Existence.} Fix the previous choices and let $\rho=\rho_j\downarrow0$.
At a live step let $X=\sum A_i<1$ after discarding and let $Y$
be the total after the new multiplications, before truncation.
Condition on all earlier grids and bits. At the fixed output
point, the grouped incoming weights now have fixed values.
The two normalized bits in a pair have means one, variances $1/2$ and covariance
$-1/4$. The covariance matrix has least eigenvalue $1/4$. Thus
\[
 Y<2,\qquad \mathbb EY=X+\tfrac1{64}\sum_i A_i^2,\qquad
 \operatorname{Var}(Y)\ge\tfrac14\sum_i A_i^2 .
\]
Since $\psi$ is increasing and $1$-Lipschitz on $[0,2]$, the expected
record is at most $\psi(\mathbb EY)-\operatorname{Var}(Y)/8\le\psi(X)$,
itself at most the preceding record. Integrate in $z$.

In a product call a position receiving the new bit active.
If there are active positions, normalize a largest active map
to the identity. The preceding product restricted to $Q$
has bounded height and a bounded number of rectangular pieces,
independently of the other maps. Indeed all earlier fields together
have finitely many grid lines. Every future position contributes
only its band edges, at most a fixed number per position.
Intersecting the resulting coordinate partitions gives the
rectangular pieces. In particular, the bound on their number
is fixed before the new mesh is chosen. If the height and number of pieces are bounded by $H,M\ge1$,
it suffices to test the integral of the inserted product minus one
on the intersection of the active \emph{image squares} with any
rectangle in $Q$, at tolerance $2^{-m-j}\sigma^2/(HM)$. This removes
all inactive parameters. To see this, split the preceding
product into its constant pieces and intersect each with all active
image squares. The pieces are fixed before sampling the new bits
and the preceding product vanishes off those squares. Summing at
most $M$ errors with coefficients at most $H$ gives the stated
tolerance after restoring the area factor $L_*^2$. Only active maps
meeting $Q$ matter, with translations in $[-1,1]^2$ and scales
at most one. In the coordinates of the larger of any two active
maps, write the smaller as $v+sy$. Sharing a pair requires
$\|(1-s)y-v\|_\infty\le2s\rho$ at the common point $y\in Q$.
If this occurs, separation implies $1-s\ge\lambda\sigma/32$ for
small $\rho$. The exceptional area is $O((\rho/(\lambda\sigma))^2)$
and cannot increase back in the largest coordinates. Indeed $\|v\|_\infty\le1-s+2\rho$ at such a point.
Off these pairwise exceptions the inserted product has mean one,
and it is bounded by $b^n$ everywhere. The integrated expectation
error therefore tends uniformly to zero.

Changing one pair affects either area test only on the images of
its two cells, of total area $O_{N,n}(\rho^2)$. In the stopping
test the incoming weights and all earlier records are already fixed. The integrands are uniformly bounded for this fixed step,
so the sum of squared sensitivities is $O_{N,n}(\rho^2)$.
Deviations at fixed tolerance
have probability at most $2\exp(-c/\rho^2)$. Indeed, reveal independent
pairs successively. The increments of the conditional expectation
have conditional ranges bounded by the corresponding sensitivities.
A centered variable in an interval of length $a$ has log moment
generating function at most $a^2t^2/8$, since its second derivative
is the variance under exponential tilting and is at most $a^2/4$.
Iterate conditionally, apply exponential Markov and optimize $t$ on
each tail. Mesh $\rho^2$ in
parameters and test endpoints gives polynomially many boxes.
Use one admissible representative per occupied box, fixed before
drawing the new bits. In particular the representative for a
product test still has a largest active map equal to the identity
and satisfies every required separation. There are at most
$C\rho^{-C}$ representatives, since the number of maps and rectangle
coordinates is bounded at the current step and each parameter
has a bounded range after normalization. Each of the
$O_{N,n}(1/\rho)$ full image grid lines moves by $O(\rho^2)$
inside a bounded square, giving total area error $O_{N,n}(\rho)$.
All stopped histories agree off these strips. This handles arbitrarily
small active scales too. In fact, the image of a grid line at
coordinate $v\in[0,1]$ has coordinate $u_{T,i}+L_T v$.
This depends Lipschitz continuously on the parameters even
when $L_T$ tends to zero. Off the strips, membership in the
image squares and the entire vector of inverse cell indices
are unchanged. In the stopping test, equality of the histories
then follows inductively, including the comparisons with one.
The factors in the earlier product need no discretization, because
the test over arbitrary rectangles has already replaced those
factors. Take $\rho$ small enough that expectation and discretization errors
each cost less than one third of the tolerances. For each of the finitely many parents the marked fraction
is the mean of independent pair fractions with expectation $b^{-1}$
and variance at most one per pair. The number of pairs in each
parent tends to infinity. Chebyshev's inequality and a union bound
over parents and representatives give all requirements with
positive probability. Fix this choice before
the next step.

\smallskip\noindent\emph{Counting observers on the connecting strips.}

Fix a finite nonempty list of normalized maps
($u_T\in[0,1]^2$, $1\le L_T\le2$) of one stage and put
$V=|\bigcup T\Omega_m|$. We claim a probability $\mu$ on the list
satisfies, for every parameter $x\in\R^3$,
\begin{equation}\label{au:cap}
 V\big(1+\sum_{j=1}^m b^j\mu(B(x,r_j/2))\big)\lesssim1 .
\end{equation}
Here a map is identified with $(u_T,L_T)$ and balls are closed
in the maximum norm. Starting from zero, add atoms $\tau\delta_T$ until the potential with kernel
$1+\sum_j b^j\ind_{\{\|T-S\|_\infty\le r_j\}}$ is at least one
everywhere on the list, adding only below one. For final measure
$\eta$ of mass $s$ this takes at most $N$ steps and gives energy
at most $3s$. Indeed its self-interaction in each addition is $\tau$, with
cross-interaction below $2\tau$. After $N$ additions the constant
term alone would give potential $N\tau\ge1$ throughout the list. The restriction of $\eta$ to
points of potential at most six has mass at least $s/2$.
Normalize this restriction to a probability $\mu$. For any $x$
fix a nearest point $x_0$ in its support. Whenever $B(x,r_j/2)$
meets that support, its intersection with the support is contained
in $B(x_0,r_j)$. The potential bound at $x_0$ therefore gives
$1+\sum_j b^j\mu(B(x,r_j/2))\le 12/s$.
It remains to prove $V\lesssim s$.

Assume $s<1/2$, since $V\le9$. Apply the stopping requirement to
the added maps. Its final integral is $O(s+\tau)=O(s)$ by
$\sum_a b^a|I_a|\lesssim1$. For each added map and each $j\ge1$
discard output points whose inverse is within $5r_j$ of any full
depth-$j$ grid line, including exterior sides. The total area in
$[0,3]^2$ discarded is at most $10^3Nm\lambda\le\tau$ by counting
at most $2(1+\rho_j^{-1})$ lines per grid.

For a remaining $z=T(y)$ with $y\in\Omega_m$ put
$s_j=\eta(B(T,r_j))$. Then $\sum b^j s_j\ge1/2$, so $s_1>0$.
For each $s_j>0$ the inverses at the corresponding atoms $S$ differ
from $y$ by at most $2r_j$, since
$S^{-1}T(y)-y=(u_T-u_S+(L_T-L_S)y)/L_S$. Hence $y$ is farther than $3r_j$
from every depth-$j$ grid line, and these atoms agree with $y$
on its band and all cells through depth $j$. Here and below
the depth-$j$ grid contains every coarser grid, including the band
edges. Write $a$ for its band.
For $y\in R_m$ all its required tests succeed.
Otherwise choose a grid edge at distance below $\zeta$ from $y$,
introduced at depth $k$. The initial grid is impossible by $s_1>0$.
For $j\ge k$ we must have $s_j=0$, because that edge lies on a
depth-$j$ line. For each $j<k$ with $s_j>0$ a point of the edge
lies in the same depth-$j$ cell as $y$, since $\zeta<r_j$.
That cell survived through $j$ by the rule introducing the edge.
In particular the edge is in the same band, using $s_1>0$.
This proves the needed survival even for observers outside $R_m$.

If $d_a=0$, then $3b^m s_1\ge1/2$, forcing an initial stop.
Otherwise $\sum_{j>d_a}b^js_j\le3b^m s_{d_a}$, so
$b^a\sum_{j\le d_a}b^js_j\ge1/8$ by $a+d_a=m$ and
monotonicity of $s_j$. If still live through the last
$j\le d_a$ with $s_j>0$, put $D_0=1$ and
$D_j=D_{j-1}(1+A_j'/64)$ for the incoming weight $A_j'$ at
the child of $y$. The atoms in $B(T,r_j)$ have the same band
and successful bits up to $j$ and share every earlier correction.
Since $A_j'<1$, the reciprocal increment is
$D_{j-1}^{-1}A_j'/(64+A_j')$.
Consequently
\[
 A_j'\ge2000 b^{a+j-1}s_jD_{j-1},\qquad
 D_{j-1}^{-1}-D_j^{-1}\ge (2000/65)b^{a+j-1}s_j .
\]
The sum of the lower bounds is at least $2000/(65\cdot 8b)>1$
while the sum of the left hand sides is less than one. Thus the final recorded
value is $7/8$ throughout the remaining union, which proves the claim.

\smallskip\noindent\emph{From products to moments.}

In any finite list, group maps by $m$, $D\le L_T<2D$ dyadic and
$u_T\in D(k+[0,1)^2)$, $k\in\mathbb Z^2$. Assign the union $U$
of the $T\Omega_{m_T}$ disjointly to covering groups. For a group
assigned area $W$ use $\omega_T=W\mu(T)/L_T^2$, transporting
\eqref{au:cap} by subtracting $Dk$ and dividing by $D$. Define
$C(T,S)=\sum_{j=1}^m b^j\ind_{\{d(T,S)<r_j/16\}}$ for equal stages
and zero otherwise. Then
\[
 \sum_T\omega_T L_T^2=|U|,\qquad
 \sup_S\sum_T\omega_T C(T,S)\lesssim1.
\]
Indeed $W/D^2\le V$, the scale ratio for a contributing pair is
between $15/16$ and $16/15$, and only boundedly many translation
groups per scale occur. In each, the parameters contributing at depth $j$ lie within
$r_j/2$ of the normalized $S$ since $\max(L_T,L_S)/D<3$.
Indeed the contribution of a group is at most
\[
 \frac W{D^2}\sum_j b^j
   \mu\big(B(((u_S-Dk)/D,L_S/D),r_j/2)\big).
\]
Apply \eqref{au:cap}, which holds for centers outside the group
as well. The estimate uses only the area and location of the assigned
set. No coverage by the positively weighted copies is required.

For fixed $a$ put $F_T=F_{m_T,a}^T$ if $m_T\ge a$, zero otherwise,
and $H_a=\sum_T\omega_T F_T$. We show
\begin{equation}\label{au:mom}
 \int H_a+\int H_a^n\lesssim w_a|U| .
\end{equation}
The first estimate follows by balance, since
$\int F_T\lesssim L_T^2 w_a$. In a product of $n$ nonzero
terms put a smallest scale first. Set $r=l_a L_1$ and let $J$
be the square centered at $u_1$ of side $20r$, abbreviating
$L_{T_i},u_{T_i}$ by $L_i,u_i$. Then
\[
 \int\prod_{i=1}^n F_{T_i}
 \lesssim r^2\prod_{i=2}^n
 \left(\avg_J F_{T_i}+\sum_{k<i}C(T_i,T_k)\right).
\]
The band may differ at its innermost boundary between stages,
but every image used here has outer side $l_a L_i$.
When the left side is positive take a common surviving point
off boundaries. Otherwise the bound is immediate. In each
position extract its first $k_i$ factors at cost $b^{k_i}$, through
the first \emph{positive} depth with image mesh below $r/128$, or
through its last test if no crossing occurs. Use $k_i=0$ only for
an intact band. Thus $k_1\le1$ with cost at most $b$, since the first
image mesh there is below $l_aL_1/1000$. For every
position $\avg_J F_{T_i}\gtrsim_p b^{k_i}$.

Here is the verification. Without a crossing the final square
has side at least $r/128$ and $F_{T_i}=b^{k_i}$ there. On an
intact band one uses the whole inner square. The common point is
within $r$ of $u_1$ in maximum norm, so in either case at least
a constant times $r^2$ of the square lies in $J$. At a crossing
with $k_i>1$ the preceding surviving parent has side at least
$r/128$. If its side is at most $r$ it is contained in $J$ and
balance gives mass $\gtrsim b^{k_i-1}r^2$. Otherwise its
intersection with $J$ contains a rectangle of both sides at least
$r/8$ near the common point. When $k_i=1$ use instead the top
or right strip of the band containing that point, each of width
$(l_a-l_{a+1})L_{T_i}\ge0.15r$ and tiled by initial cells.
This also gives a rectangle of both sides at least $r/8$ in $J$,
including when the initial mesh was already very small.
In either rectangle the complete horizontal pairs of children
cover a fixed proportion, since their image mesh is below $r/128$.
The rows and pair endpoints align across parent boundaries, and
the incomplete boundary rows and columns remove at most $2r/128$
vertically and $4r/128$ horizontally. Each such pair has a marked child. Balance on the
descendants of these children gives the required mass.

At each remaining step $(m,j)$ keep participating positions in
increasing index order, omitting a factor at cost $b$ when its
parameter has distance $d<\lambda\rho_{j-1}/16$ from one already
kept at that step. With $c_i>0$ omissions in position
$i$, the last omitted step $j\ge k_i+c_i$ gives
$b^{k_i+c_i}\le b C(T_i,T_k)$ for some $k<i$, since $j-1\ge1$.
Delete kept factors one step at a time in reverse lexicographic
order, removing all factors retained at a given step together.
All remaining factors are earlier, so the product requirement applies
even though extraction and omission may have created gaps.
At each deletion $\sigma L_*<r/128$ since every participating
position has already crossed the mesh threshold. In detail, a
kept factor at depth $j$ comes from a position with $k_i<j$.
Since a test remains, extraction ended at a crossing and
$\rho_{j-1}L_i\le\rho_{k_i}L_i<r/128$, also for the largest
active scale.
The errors before restoring the costs sum to at most
$r^2\sum_{m,j}2^{-m-j}$. At every deletion each active image square still has its
band restriction in the product. Thus omitted factors never
require testing a bare bit outside its image square. The bare
intersection lies in the first image band of area at most $r^2$. Restoring each cost $b^{k_i+c_i}$
for $i\ge2$ by the average when $c_i=0$ and by the indicated
interaction otherwise proves the product bound, since the first
position has no omissions and its cost is at most $b$.
In particular the argument permits coincident positions in the
moment expansion. Whenever two copies of one label participate
at the same step, at most one can be kept there.

Sum first over positions $n,n-1,\ldots,2$, dropping their scale
restrictions in the upper bound. With earlier positions fixed,
$J$ is fixed as well, and the $i$th sum is bounded by
\[
 \sum_{T_i}\omega_{T_i}
 \left(\avg_J F_{T_i}+\sum_{k<i}C(T_i,T_k)\right)
 \le \avg_J H_a+(i-1)\sup_S\sum_T\omega_TC(T,S).
\]
Thus each elimination costs at most $\avg_J H_a+O_n(1)$,
independently of the remaining positions other than $T_1$.
Every point assigned to the group of $T_1$
is within $3L_{T_1}$ of $u_1$ in maximum norm, since all its image
squares lie in $D(k+[0,3]^2)$. Thus at every such point
$\avg_J H_a$ is bounded by $\mathcal M_a H_a$,
the supremum of averages over squares whose concentric
$10/l_a$ dilates contain the point. This operator has weak $(1,1)$
constant $O(1/w_a)$, since enlarging each square by $10/l_a$
bounds its average of the nonnegative input by
$(10/l_a)^2\asymp 1/w_a$ times the average on the enlarged
square. The operator also contracts $L^\infty$. Truncation at half the level and
distribution integration give strong $L^n$ norm $O_n(w_a^{-1/n})$.
For every possible first label in a group the same maximal
function dominates its cube average at each assigned point.
Integrate at these points and sum the groups. Including at most $n$
choices for the first position, this gives
\[
 \int H_a^n\lesssim w_a\int_U(1+\mathcal M_a H_a)^{n-1}
 \lesssim w_a|U|+(w_a|U|)^{1/n}\|H_a\|_n^{n-1}.
\]
Indeed H\"older's inequality bounds the integral of
$(\mathcal M_a H_a)^{n-1}$ on $U$ by
$|U|^{1/n}\|\mathcal M_a H_a\|_n^{n-1}$.
Dividing by $w_a|U|$ gives $x^n\lesssim 1+x^{n-1}$ for
$x=\|H_a\|_n/(w_a|U|)^{1/n}$, proving \eqref{au:mom}.

Here the first-position sum on each group uses
$r^2=l_a^2 L_1^2\asymp w_a L_1^2$ and the identity
$\sum_{\rm group}\omega_T L_T^2=W$. All the norms before absorption
are finite for a finite list.
\end{proof}

\subsection{The one-dimensional variant}
Set $B_m=b^m$, take $m\ge m_0$ so $2^{-4m_0}<1/128$ and write
$T(u)=u_T+L_Tu$ on the line. Constants below are uniform over all later stages.

\begin{lemma}\label{artexp:selection}
Prescribe $0<h_m\le2^{-4m}$. There are finite unions $X_m$ of
open intervals in $(0,1)$ with $|X_m|\asymp B_m^{-1}$, such that
\[
 \sup_{u\in(0,1)}\operatorname{dist}(u,X_m)\le 2h_m,\qquad
 B_m|X_m\cap J|\lesssim |J|+h_m
\]
for every interval $J$. Choose an open interval $Y_m\subset(0,1)$,
possibly empty, of length at most $M/B_m$ for each $m$, with
fixed $0\le M<\infty$,
and put $G_m=X_m\cup Y_m$. For any $d\ge1$ let
$R=TG_m\times Q'_T$ with $Q'_T$ any open axis-parallel cube
of side $L_T$ in $\R^{d-1}$, the transverse factor being omitted
on the line. Use the stage, map and transverse cube as the label
of $R$. Put
\[
 P_df(x)=\sup_{R\ni x}\frac1{L_T^d}\int F_R|f|,\qquad
 F_R=B_m\ind_{TX_m\times Q'_T}.
\]
The same sets $X_m$ work for all $M$, all such intervals and
every integer $n\ge2$. With $p_n=n/(n-1)$ and a constant
$C_d$ depending only on dimension,
\begin{equation}\label{artexp:allmom}
 |\{P_df>v\}|\le C_d n\left(\frac{1+M}{v}\right)^{p_n}
                   \|f\|_{p_n}^{p_n}\qquad(v>0).
\end{equation}
In fact, fix any centers $c_m\in(0,1)$. At each stage allow
the empty set and \emph{all} open intervals $Y\subset(0,1)$
containing $c_m$, in place of the single $Y_m$. For the resulting
copies $R=T(X_m\cup Y)\times Q'_T$ set
\[
 D_R=1+B_m|Y|,\qquad
 \widetilde P_df(x)=\sup_{R\ni x}
       \frac{1}{D_R L_T^d}\int F_R|f|.
\]
Then $|\{\widetilde P_df>v\}|\le C_d n v^{-p_n}\|f\|_{p_n}^{p_n}$.
In particular \eqref{artexp:allmom} follows by taking $c_m\in Y_m$
when $Y_m\ne\varnothing$. These suprema have open strict superlevels.
Moreover
\begin{equation}\label{artexp:corr}
 B_m^2|X_m\cap(X_m+u)|\lesssim
 \ind_{\{|u|<1\}}+B_m\ind_{\{|u|<h_m\}} .
\end{equation}
\end{lemma}

\begin{proof}
Use the construction of Lemma~\ref{masks} with a single band $(0,1)$,
$d_0=m$, $w_0=l_0=1$, initial mesh one, and $\rho_1<h_m$.
At stage $m$ impose the product requirement for lists of up to
$N_m^*=\lceil B_m\rceil$ positions, including inactive positions.
This is a finite order at each step, so the new mesh may be
chosen sufficiently small. The order increases with the stage,
while the tolerance below is independent of this order.
The stopping rule is unchanged. Neither requirement involves
any extra intervals or centers. Let $X_m$ be the union of the
open surviving cells. Every reverse deletion on a list of length
$n$ below uses only stages $N_m^*\ge n$. Thus no earlier choice
is required to satisfy additional tests retrospectively.

With $Z_{m,j}$ denoting $b$ times the bit at depth $j$,
$B_m\ind_{X_m}=\prod_{j=1}^m Z_{m,j}$ a.e. Require the proportion
of children marked one in each parent at step $j$ to lie between
$b^{-1}(1-2^{-j-2})$ and $b^{-1}(1+2^{-j-2})$. Multiplication of
the bounds at later steps gives, on each surviving cell $C$ of depth $j$,
\[
 \prod_{j<i\le m}(1-2^{-i-2})\le
 \frac{B_m|X_m\cap C|}{b^j|C|}\le\prod_{j<i\le m}(1+2^{-i-2}),
\]
including $j=0$. The asserted distance and interval estimates
follow from the first grid. Each pair has a surviving child with
descendants, and the first-level cells meeting $J$ have total
length at most $|J|+2\rho_1$.

Use the same parameters $\tau,N,\lambda,r_j$. We detail the
changes in the proof of the lemma. For products use tolerance
$2^{-m-j}\sigma L_*$, and use the stopping rule on $[0,3]$ with
initial weight $2000\tau$ on each image interval. The inverse
pair coincidence estimate now excludes length
$O(\rho/(\lambda\sigma))$ per active pair. Each bit pair affects
length $O_{N,N_m^*}(\rho)$, so the squared sensitivities at this fixed
step sum to $O_{N,N_m^*}(\rho)$, giving $\exp(-c/\rho)$ tails up to a
constant. Moving grid endpoints on the same parameter mesh
$\rho^2$ costs $O_{N,N_m^*}(\rho)$ in length. The drift,
balance and simultaneous choice arguments are unchanged.

Apply the potential construction to a finite horizontal list
in $[0,1]\times[1,2]$ at one stage, using $V=|\bigcup_T TX_m|$.
After removing the strips within $5r_j$ of the full grid endpoints
in the added maps, including both sides of zero and one, at cost $O(Nm\lambda)=O(\tau)$, the preceding
stopping argument gives $V\lesssim s$. Indeed if $s<1/2$ then
$\sum_j b^j s_j\ge1/2$ for each target, and each positive $s_j$
counts atoms surviving with it through $j$. If $s\ge1/2$ use
$V\le3$. Thus \eqref{au:cap} holds with an absolute constant
for these horizontal parameters in $\R^2$.

\smallskip\noindent\emph{Selection for varying intervals.}
Fix $n\ge2$ and a finite nonempty list of copies with $N_m^*\ge n$.
For a label $T$ including the transverse cube and the interval,
write $D_T=D_R$ and $F_T=F_R$. Split the observer set of
each copy into the two possibly overlapping parts
$TX_m\times Q'_T$ and $TY\times Q'_T$, omitting empty parts.
Use separate labels for the parts, each with the same integral test.
Group labels by part type, stage, dyadic $D\le L_T<2D$ and
lower corner of $I_T=T(0,1)\times Q'_T$ in $D(k+[0,1)^d)$,
$k\in\mathbb Z^d$. Assign the points of the total union $U$
disjointly to the first group covering them in a fixed order.
All points assigned to a group lie in $D(k+[0,3]^d)$.
Write $W$ for its assigned volume.

For horizontal parameters at the same stage set
\[
 C(T,S)=\sum_{j=1}^m b^j\ind_{\{d(T,S)<r_j/16\}}
\]
if the transverse cubes intersect, and zero otherwise, also
setting $C(T,S)=0$ for different stages. Here $d(T,S)$ is the
normalized parameter distance of Lemma~\ref{masks} in one
coordinate, and the transverse condition is vacuous for $d=1$.
We choose weights such that
\begin{equation}\label{iii32:charge}
 \sum_{T\ {\rm in\ group}}\omega_T L_T^d=W,\qquad
 \sup_S\sum_T\frac{\omega_T}{D_T} C(T,S)\lesssim_d 1 .
\end{equation}
For each $S$ only boundedly many groups can contribute. A nonzero
charge forces comparable scales, horizontal origins at distance
less than $\max(L_T,L_S)/16$ and intersecting transverse cubes.

In a group of the first type, subtract $Dk$ and divide by $D$.
Use the probability $\mu$ from \eqref{au:cap} on its normalized
horizontal list, choosing one lift per distinct map. Put
$\omega_T=W\mu(T)/L_T^d$ on the chosen lifts and zero elsewhere.
Since $W/D^d\le 3^{d-1}V$, the charge bound follows from
\eqref{au:cap} and $D_T\ge1$. Indeed the maps charged at $j$
lie within $r_j/2$ of the normalized horizontal parameter of
$S$, since both scales are at most $3D$. Writing $S_0$ for this
parameter, the cost in the group is bounded by
\[
 \frac{W}{D^d}\sum_j b^j\mu(B(S_0,r_j/2))\lesssim_d1 .
\]
The chosen lift need not cover the points assigned to its group.
The assignments are used only for their volume and location.

In a group of the second type enclose $TY$ in the interval $J_T'$
centered at $T(c_m)$ of length $L_T\max(2|Y|,B_m^{-1})$.
Greedily retain disjoint intervals in decreasing length order,
so their triples cover all the intervals. Since $Y$ contains
$c_m$, each $TY$ lies in $J_T'$. The transverse projections all
lie in a single cube of side $3D$. Consequently
$W\le 3(3D)^{d-1}\sum_{\rm kept}|J_T'|$. Use
\[
 \omega_T L_T^d=W\,|J_T'|/\sum_{\rm kept}|J_S'|
\]
on this selection and zero elsewhere. Since
$|J_T'|\le 2L_T D_T/B_m$ and $L_T\ge D$, this gives
$\omega_T/D_T\lesssim_d B_m^{-1}$. For a fixed $S$ of the same
stage any contributing center is at distance at most $3Dr_1/8$
from $S(c_m)$. Since $r_1\le\tau/10^4\le B_m^{-1}/10^4$,
all these intervals contain $S(c_m)$. At most one was retained,
and $C(T,S)\le\sum_j b^j\lesssim B_m$. This proves
\eqref{iii32:charge}, uniformly in the interval lengths.

\smallskip\noindent\emph{Moments.}
Put a smallest scale $r=L_1$ first, and take $J$ to be the cube
centered at the lower corner of $I_{T_1}$ of side $20r$.
With an absolute $A_d$ for fixed dimension,
\[
 \int\prod_{i=1}^n F_{T_i}
 \le A_d^n r^d\prod_{i=2}^n
 \left(\avg_J F_{T_i}+\sum_{k<i} C(T_i,T_k)\right).
\]
For a positive integral, the transverse cubes have a common point
and intersection volume at most $r^{d-1}$. Each transverse cube
has at least $r^{d-1}$ volume inside the transverse projection of
$J$, since the common point is at distance at most $r$ from its
center in maximum norm. It suffices therefore to prove the
one-dimensional product bound in the horizontal variable.
Indeed extract through the first mesh below $r/128$ as before.
For a positive product integral a surviving parent of length
in $[r/128,r]$ pays by balance, a longer one has a subinterval
of length $r/2$ in $J$ covered except for length $4r/128$ by
complete pairs, and if there is no crossing the last surviving
interval contributes length at least $r/128$ in $J$.
These comparisons cost an absolute factor per position. Every
step used in reverse deletion has a product test for all $n$
positions because $N_m^*\ge n$. In the horizontal estimate $k_1=1$ because $\rho_1<h_m<1/128$.
All kept steps occur strictly after a crossing, so the active
parent mesh satisfies $\sigma L_*<r/128$ at each deletion,
even if distinct stages occur in the product. The bare integral
plus errors is at most $r+r\sum_{m,j}2^{-m-j}\le2r$. Each position with an omission
again costs at most $b$ times one interaction, which gives the
claimed dependence on $n$. Applying this product bound on
the line to $n=2$ at equal unit scales proves \eqref{artexp:corr}, since
$\int F_T\lesssim 1$, $C(T,S)$ vanishes for separations at least
$h_m$ and is $O(B_m)$ otherwise, and the intersection has length
zero at separations at least one.

Set $H=\sum_T(\omega_T/D_T)F_T$. By balance
$\int H\lesssim |U|$. Discard each group for which any first
cube $J$ of that group has $\avg_J H>K_d$. Each such $J$
contains the entire assigned set of the group by the bound on
its location. Thus the discarded weight $\sum\omega_T L_T^d$
is at most $|U|/2$ for sufficiently large $K_d$, by the cube
weak estimate and disjointness of the assignments. In this step
$H$ is computed before discarding any group. Each surviving
first cube has average of that same $H$ at most $K_d$, even if
some discarded groups overlap the retained cubes.
For the remaining density $H_0$ we now have
\[
 \int H_0^n\le n A_d^n |U|(K_d+C_dn)^{n-1}
             \le (C'_d n)^n |U| .
\]
In fact in the product expansion allow $n$ choices of a smallest
position. Sum in reverse order from $n$ to $2$. Each average
term costs at most $\avg_J H$ and the interactions cost at most
$C_dn$ by \eqref{iii32:charge}. Finally sum
$(\omega_{T_1}/D_{T_1})r^d$ over first labels.

If every copy of the list succeeds at $v$ for $\widetilde P_d$,
multiply each retained inequality $vD_T L_T^d<\int F_T|f|$
by $\omega_T/D_T$ before
summing. The part labels may repeat an integral, but their total
weight is counted exactly by the disjoint group assignments. Hence
\[
 \tfrac12 v|U|\le
 v\sum_{T\ {\rm retained}}\omega_T L_T^d
 \le\int H_0|f|\le C'_d n |U|^{1/n}\|f\|_{p_n}.
\]
Exhausting open unions gives the required weak bound on these
stages since $n^{p_n}=n\,n^{1/(n-1)}\le2n$ by $n\le2^{n-1}$. All earlier stages together have
$B_m<n$ and are bounded by $n M_{\rm cube}f$. Apply Jensen's
inequality and the cube weak estimate to $|f|^{p_n}$ to get
the same bound. This proves both assertions.
\end{proof}

\section{An exponential halo and simultaneous divergence}\label{artexp:section}

The following construction answers the second alternative of
Goel \cite[Question 11.2]{goel}, concerning simultaneous failure on
all finite powers. Theorem~\ref{log31:main} proves the logarithmic alternative in every dimension.
The example below has exponential growth and is proved independently.
For a diameter set $D$ write $\Phi_{\B,D}$ for the halo computed
using only members of those diameters. A uniformly averaged placement
of $G$ at scale $L$ means the average of the integrals normalized by
$|LG|$ over $x+L(G-z)$, where $z$ is uniform in $G$.

\begin{theorem}\label{artexp:main}
In each $d\ge1$ there is an invariant density basis of finite unions
of open boxes with
\[
   \Phi_{\B,\{r\}}(t)\asymp\Phi_{\B}(t)\asymp e^{t-1}
           \qquad (t>1,\ r>0),
\]
where the first test uses only sets of diameter $r$. Even at a single fixed diameter the maximal
operator fails restricted weak type $(p,p)$ for every finite $p\ge1$.
One nonnegative compactly supported function in all these $L^p$ spaces
has infinite supremal average at every point of $[0,1]^d$ and every
prescribed diameter $0<r\le1$. Nevertheless the maximal operator
obtained by averaging placements at each fixed shape and scale has
weak type $(1,1)$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{artexp:main}]
Set $s_m=m\log b+\log m$, take $m_0$ large enough that
$s_m>2$ for $m\ge m_0$ and use $h_m=2^{-4m}$ in
Lemma~\ref{artexp:selection}. Choose $Y_m$ centered at $1/2$ of length
$y_m$ so that $|G_m|=s_m y_m$. Indeed the continuous difference
$|X_m\cup Y_m|-s_my_m$ changes weak sign between $|X_m|/s_m$
and $|X_m|/(s_m-1)$. Thus
\[
   y_m\asymp e^{-s_m},\qquad h_m\ll y_m,\qquad
   |G_m|\asymp B_m^{-1}.
\]
Increase $m_0$ so $2h_m<y_m/10$ and $y_m<1/4$.
Use all translates and positive dilates
of $G_m\times(0,1)^{d-1}$, omitting transverse factors on the line.
For $t>s_m$ the input $3Y_m\times(0,1)^{d-1}$ activates the unit
cube including its boundary, where $3Y_m$ is the concentric enlargement.
Indeed each horizontal observer in $[0,1]$ is at distance
strictly below $2h_m$ from a point of $X_m$, by a complete
first-level pair whose closure contains it and $\rho_1<h_m$. Thus a
translation of this size places the observer while
keeping the translated $Y_m$ inside $3Y_m$. For a transverse
boundary point shift the open transverse cube slightly to
contain the point, retaining an overlap fraction greater than
$s_m/t$, possible by strictness. At any prescribed diameter,
rescale the whole configuration
by the same factor, preserving the ratio $1/(3y_m)$ of output
to input. For $t>s_{m_0}$ the largest $m$ with $s_m<t$ satisfies
$t-s_m\le s_{m+1}-s_m\le\log(2b)$, hence $1/(3y_m)\gtrsim e^t$.
On the remaining bounded range use one copy. A restricted weak
$(p,p)$ estimate would give a halo at most $Ct^p$.

For $t\ge2$ the stages $s_m\le t+1$ are dominated by
$C e^t/t$ times the cube maximal operator, by the enclosing cube
and $B_m=e^{s_m}/m\asymp e^{s_m}/s_m$. They cost $O(e^t)|E|$ on
an indicator $\ind_E$ by weak type $(1,1)$. For $s_m>t+1$ the
interval contributes at most $1/s_m$ to any indicator average.
The $X_m$ term must therefore exceed $1/(t(t+1))$ on a successful
copy. Here and below decompose $G_m$ disjointly as $Y_m$ and
$X_m\setminus Y_m$, and bound the latter by the entire $X_m$ for
nonnegative integrands.

Here $\sup_m B_my_m<\infty$, so the interval choices satisfy
Lemma~\ref{artexp:selection} with a common $M$.
On each copy $R$ through $x$ the $X_m$ part is dominated by
$P_d\ind_E(x)/(B_m|G_m|)\lesssim P_d\ind_E(x)$. By the weak
$(2,2)$ estimate these stages cost $O(t^4)|E|$.
This proves the upper estimate, also for smaller $t$ by monotonicity.
Density follows from Section~\ref{art:one}. We also record
that for $f\in L^2_{\rm loc}$ the $X_m\setminus Y_m$ part of
the oscillation tends to zero uniformly a.e. as diameter shrinks.
Localize $f$ on a larger cube and take continuous approximants
$g$ in $L^2$. On the smaller cube the limsup is at most
$C(P_d(f-g)(x)+|f-g|(x))$. The exceptional measure tends to zero
by the weak $(2,2)$ bound.

For the divergent input choose a dense sequence $(c_k)_{k\ge1}$ in $[-2,3]$,
put $U_m=\bigcup_{k\le m}(c_k-4y_m,c_k+4y_m)$ and take
\[
 f(x)=\ind_{(-2,3)^{d-1}}(x')\sup_m s_m^2\ind_{U_m}(x_1).
\]
The support lies in a fixed compact box and
$\int f^p\lesssim_d\sum_m m y_m s_m^{2p}<\infty$ for each
$1\le p<\infty$. Set infinite values to zero on a null set.
This leaves every copy integral unchanged simultaneously. Fix $x\in[0,1]^d$ and $0<r\le1$.
Scale the prototype by $L=r/(\diam(G_m)^2+d-1)^{1/2}$, so
$r/\sqrt d\le L\le 2$ by the first-grid distance bound.
Fix $k$ with $|c_k-x_1|<r/(4\sqrt d)$. For all sufficiently large
$m\ge k$ choose $z\in X_m$ within $2h_m$ of
$1/2+(x_1-c_k)/L\in(1/4,3/4)$. For $u\in Y_m$,
$|x_1+L(u-z)-c_k|\le L(y_m/2+2h_m)<4y_m$.
Center the transverse cube at $x'$, so it lies in $(-2,3)^{d-1}$.
The selected average is at least $s_m^2y_m/|G_m|=s_m$.
The input was fixed before $x,r$ were chosen.

For $R_m=G_m\times(0,1)^{d-1}$ and any integrable $f$,
the average over uniformly
distributed anchors is
\[
 \frac1{|R_m|^2}\int_{R_m}\int_{R_m}|f(x+L(y-z))|\,dy\,dz
 =\int |f(x+Lu)|\,\frac{|R_m\cap(R_m+u)|}{|R_m|^2}\,du.
\]
The kernel here is continuous by translation continuity in $L^1$
and has compact support. Its normalized dilates depend continuously
on $L>0$ in the uniform norm, locally with common compact support.
Thus for locally integrable inputs the supremum over $L$ can use
positive rational values, proving measurability.
In the first coordinate the two mixed intersections of $X_m$
and a translate of $Y_m$ cost
$O((y_m+h_m)/B_m)=O(y_m/B_m)$ each by the interval estimate.
After normalization these cost $O(B_my_m)=O(1)$ on $(-1,1)$. Using
\eqref{artexp:corr} and the interval self-intersection, the full
undilated kernel is bounded by
\[
 C\ind_{(-1,1)^d}
 +C\left(B_m\ind_{\{|u_1|<h_m\}}
          +B_m^2y_m\ind_{\{|u_1|<y_m\}}\right)
          \ind_{(-1,1)^{d-1}}(u').
\]
The first term gives a single cube maximal bound for all stages.
For each remaining box its dilates have maximal weak $(1,1)$
constant bounded by a dimensional multiple of its kernel mass.
Indeed a fixed diagonal change takes its normalized averages to
cube averages, and the two Jacobians in the weak estimate cancel.
For level $v$ take the union of the common cube test and the
two box tests per stage at level $v/3$, absorbing the constants into
the kernels. Since $\sum_m(B_m h_m+B_m^2y_m^2)<\infty$, their total
cost is $O(\|f\|_1/v)$. This proves the claimed weak estimate.
On any compact cube restrict $f$ to a fixed larger cube and approximate
in $L^1$ there by continuous $g$. For small diameters the averaged
oscillation is bounded by the modulus of continuity of $g$, the
averaged maximal function of $f-g$ and $|f-g|(x)$. The weak estimate
gives vanishing averaged oscillation a.e., uniformly in the shapes.
In particular the fraction of placements with error above any
fixed tolerance tends to zero by Markov's inequality. The same holds
after any probability average over diameters below a shrinking cutoff.
\end{proof}

\begin{corollary}[Sharp native oscillation]\label{artexp:one}
For the preceding basis and $e^{|f|}\in L^1_{\rm loc}$,
\[
 \lim_{\rho\downarrow0}
 \sup_{\substack{x\in R\in\B\\ \diam R<\rho}}
       \frac1{|R|}\int_R|f-f(x)|\le1\qquad\text{a.e.}
\]
A nonnegative compactly supported native input attains one almost
everywhere on the unit cube, even for the upper signed error.
\end{corollary}
\begin{proof}
Here $f\in L^2_{\rm loc}$. For the $X_m$ term the same
approximation argument in $L^2$ with $P_d$ gives vanishing oscillation
a.e.
The enclosing cube average of $e^{|f-f(x)|}$ is eventually bounded
by a finite $C_x$ at a.e.\ $x$, by cube differentiation applied to
$e^{|f|}$. The $Y_m$ box occupies fraction $y_m$ of that cube and
fraction $1/s_m$ of the copy. Jensen's inequality bounds its contribution
by $\log(C_x/y_m)/s_m\to1$ as $m\to\infty$. For any fixed finite
set of stages use cube differentiation with bounded volume ratios.
More explicitly, the limsup over all stages is at most
$\sup_{m\ge m_1}\log(C_x/y_m)/s_m$ for each $m_1\ge m_0$,
on the common full-measure set of points above. Since
$\log(1/y_m)=s_m+O(1)$, sending $m_1$ to infinity proves the bound.
For sharpness replace $s_m^2$ in the divergent input by
$s_m-\sqrt{s_m}$. The integral of $e^{|f|}-1$ is finite by
$\sum m e^{-\sqrt{s_m}}<\infty$. In the same placements the signed
contribution of $Y_m$ is at least
$(s_m-\sqrt{s_m}-|f(x)|)/s_m$, and the remaining signed contribution
is bounded below by minus the $X_m$ oscillation. Take $m$ sufficiently
large at successively smaller prescribed diameters.
\end{proof}

\begin{corollary}[The exponential heart]\label{artexp:heart}
On the unit cube, with zero extension, the largest
rearrangement-invariant class of integrable inputs differentiated by
this basis is
\[
       \left\{f:\ \int_{(0,1)^d}e^{c|f|}<\infty
                         \text{ for every }c>0\right\}.
\]
More precisely, given a nonnegative decreasing $h\in L^1(0,1)$, the
oscillation in Corollary~\ref{artexp:one} for each $f^*\le h$ is
bounded almost everywhere by
$\ell=\limsup_{u\downarrow0} h(u)/\log(1/u)$.
A nonnegative $f$ equimeasurable with $h$ attains $\ell$ a.e.\
on the cube, even for the upper signed error. If $\ell=\infty$,
its supremal average is infinite at every interior point and every
sufficiently small prescribed diameter there.
\end{corollary}
\begin{proof}
For $a>\ell$ compare $h(u)$ near zero with $a'\log(1/u)$,
$\ell<a'<a$, and apply Corollary~\ref{artexp:one} to $f/a$.
Conversely, extend $h$ by zero beyond one and use the right
limit at zero. With the same dense sequence take
$g(x)=\sup_{k\ge1} h(2^{k+1}|x_1-c_k|)$ on the cube.
At a positive level the $k$th summand covers length at most $2^{-k}$
times the distribution of $h$ at that level. Hence $g^*\le h$
a.e., and we may set infinite values to zero on a null set.

We can increase $g$ a.e.\ to an equimeasurable copy $f$ of $h$.
On the unit cube assign to $x$ the rank
\[
 U(x)=|\{g>g(x)\}|+|\{z:g(z)=g(x),\ z_1\le x_1\}|.
\]
The rank is measurable by integration, using a Borel representative
of $g$. It is uniform on $(0,1)$. Indeed for $0<t<1$ and $a=g^*(t)$
the masses $|\{g>a\}|$ and $|\{g\ge a\}|$ bracket $t$.
The ranks on $\{g>a\}$ are at most the lower mass and those on
$\{g<a\}$ are at least the upper mass. On a tie of positive measure
$m_a$, put $H(s)=|\{g=a,\ x_1\le s\}|$. This continuous
function ranges from zero to $m_a$. For $0<r<m_a$ take the last
$s$ with $H(s)=r$. Then $\{g=a,\ H(x_1)\le r\}$ has measure
$H(s)=r$, giving uniform measure on the intervening rank interval. Hence $|\{U<t\}|\le t\le
|\{U\le t\}|$ for every $t$, which gives equality by taking
one-sided limits. Up to null sets $\{g>a\}=\{U<|\{g>a\}|\}$
for all rational $a$, and thus $g=g^*(U)$ a.e.
Take $f=h(U)\ge g$ a.e., again modifying on a null set if needed.

Fix an interior point $x$ and a diameter $r<\operatorname{dist}
(x,\partial(0,1)^d)$, with $r\le1$. In the preceding placements
$k=k(x,r)$ is fixed while $m\to\infty$. The copies stay in the cube.
The short interval contributes at least $h(2^{k+3}y_m)/s_m$ to
the average of $f$, by $f\ge g$ a.e.\ and the bound
$|x_1+L(u-z)-c_k|<4y_m$ there. Its lower bound has limsup $\ell$. Indeed
$\log(1/(2^{k+3}y_m))=s_m+O_k(1)$ has bounded successive differences
and tends to infinity. For each large $v$ its first crossing of $v$
lies in $[v,v+O_k(1)]$, so monotonicity compares the numerator
from below with $h(e^{-v})$. For the reverse inequality use the
definition of the limsup along these same arguments and
$\log(1/(2^{k+3}y_m))/s_m\to1$.

For $\ell=\infty$ this already gives divergence. For finite $\ell$,
$f\in L^2$ and the signed average of $f-f(x)$ is at least
the same interval bound minus $f(x)/s_m$ and the oscillation
on the $X_m$ part.
To justify this order of limits, outside one null set and for
each $\epsilon>0$ there is $\rho=\rho(x,\epsilon)>0$ such that
the last error is below $\epsilon$ on \emph{every} copy of
diameter below $\rho$. This is the uniform conclusion obtained
from the weak $(2,2)$ estimate. For each fixed $r<\rho$ also
satisfying the interior restriction, the limsup in $m$ gives a
supremal signed error at that diameter of at least $\ell-\epsilon$.
Now let $r$ and then $\epsilon$ decrease to zero.
Finally $\ell=0$ exactly when all exponential moments are finite.
For necessity use $u e^{c h(u)}\le\int_0^1 e^{ch}$ for each $c>0$.
For sufficiency use the logarithmic comparison above. Every
rearrangement-invariant class containing any function with
$\ell>0$ contains the corresponding $f$ with positive upper signed
error. This proves maximality without any solidity assumption.
\end{proof}

\section{Translation invariance and diameter cutoffs}\label{art:translation}

Without dilation invariance one can prescribe the critical level at
each available diameter. Write $\B_D$ for the members of diameter
in $D$. No measurability condition on $D$ is needed, since each
strict halo is a union of open sets.

\begin{theorem}\label{art:cut}
Let $\mathcal D\subset(0,\infty)$ have zero in its closure.
A function $a:\mathcal D\to[0,1]$ can be realized in every dimension
by a translation-invariant Busemann--Feller density basis of finite
unions of open boxes, with available diameters exactly $\mathcal D$
and
\[
 C_{\B_D}(\alpha)<\infty
 \quad\Longleftrightarrow\quad
 \alpha>\sup_{r\in D} a(r)
 \qquad(\varnothing\ne D\subset\mathcal D,\ 0<\alpha<1),
\]
if and only if $\sup_{r\in\mathcal D,\,r<\epsilon}a(r)\to0$
as $\epsilon\downarrow0$.
For the constructed basis, simultaneously for every nonempty $D$
and $a_*=\sup_D a<\alpha<1$, write $R=(1-a_*)/(\alpha-a_*)$.
Then
\begin{equation}\label{art:cutrate}
 R\le C_{\B_D}(\alpha)
 \le C_d R\log(eR).
\end{equation}
In particular the logarithmic growth exponent at each threshold
$a_*<1$ is exactly one,
\[
 \lim_{\alpha\downarrow a_*}
 \frac{\log C_{\B_D}(\alpha)}{\log(1/(\alpha-a_*))}=1 .
\]
\end{theorem}

\begin{proof}
First, for any translation-invariant density basis and fixed
$0<\alpha<1$ some upper diameter cutoff has a finite test at
$\alpha$. Otherwise at each step $j\ge1$ choose an input set $E$ and a finite
list of successful witnesses of diameter below $2^{-j}$ whose union
$U$ satisfies $|U|>K_j|E|$, with arbitrarily large $K_j$. Partition space into unit
lattice cubes. Some cube has covered volume $u>0$ exceeding
$K_j/3^d$ times the input volume in its concentric triple, by
bounded overlap. Indeed, if the reverse inequality held in every
cube $Q$, summation would give $|U|\le (K_j/3^d)\sum_Q
|E\cap 3Q|=K_j|E|$. Every listed copy meeting the chosen cube lies
in its triple up to boundaries. Project the restricted input and covered
portion modulo the unit lattice. Periodic repetition of the input
preserves success on this portion of torus volume $u$. For $N=\lceil j/u\rceil$ independent uniform
torus shifts the expected uncovered measure is
$(1-u)^N\le e^{-j}$. Thus some $N$ shifts leave uncovered
measure at most $e^{-j}$. Use the periodic union of
these shifted inputs restricted to $(-1,2)^d$ to preserve the
translated witnesses meeting the unit cube. Its measure is at most
$3^{2d}(j+1)/K_j$. Choose $K_j$ so the sum is less than $1/2$.
Since $\sum_j e^{-j}<\infty$, almost every point in the cube
is covered at all sufficiently large steps. The union of all inputs
has indicator upper derivative at least $\alpha$ there but vanishes
on a positive part of the cube. This contradicts density. Applying
the resulting cutoff for each $0<\alpha<1$ to the proposed threshold
identity gives the necessary limit.

Conversely use the sets $X_m$ from Lemma~\ref{artexp:selection}
with $h_m=2^{-4m}$. For each $r\in\mathcal D$ with $0<a(r)<1$
put $q=a(r)$ and for every sufficiently large $m$ choose the
central interval $Y$ of length $y=q|G|$, $G=X_m\cup Y$.
Continuity gives a solution in
$[q|X_m|,q|X_m|/(1-q)]$. Take $m$ large enough that $y<1/4$
and $2h_m<y/10$. Include all translates of
$G\times(0,1)^{d-1}$ scaled to diameter $r$. At $a(r)=1$ use
the same prescription for every $q=1-1/n$, $n\ge2$, and at
$a(r)=0$ use only cubes of diameter $r$.

First observe that
\[
 B_m|G|=\frac{B_m|X_m\setminus Y|}{1-q}\asymp\frac1{1-q}.
\]
The upper bound follows from $B_m|X_m|\lesssim1$. For the lower
bound the complete first-level pairs in $(0,1/4)$ cover length
at least $1/8$, since $\rho_1<1/128$. Each has a marked child with
balanced descendants and the whole interval misses $Y$.

Suppose $a_*<\alpha$, so $R\ge1/\alpha$. On a successful
noncube copy through $x$, let $u$ be the density of the input
$E$ on $TY\times Q'_T$ and put
\[
 Z=B_m L_T^{-d}|E\cap (TX_m\times Q'_T)|.
\]
By splitting $G$ disjointly as $Y$ and $X_m\setminus Y$,
\[
 Z>B_m|G|(\alpha-qu),\qquad
 \frac{B_m|G|}{1+B_m y}\gtrsim1.
\]
The second inequality uses $y\le|G|$ and $B_m|G|\gtrsim1$.
We split according to the observer.
\begin{enumerate}
\item If $x_1\in TX_m$, then
$Z\gtrsim(\alpha-q)/(1-q)\ge1/R$. Use
$\widetilde P_d$ in Lemma~\ref{artexp:selection} with empty
extra interval at the original scale.
\item If $x_1\in TY$ and $u\le\alpha/2$, then
$Z/(1+B_m y)\gtrsim\alpha\ge1/R$. Use the same operator
with $c_m=1/2$ and all central intervals simultaneously.
In both cases it may use arbitrary scales even though the
basis under test uses prescribed diameters.
\item If $x_1\in TY$ and $u>\alpha/2$, then
$M_1(M'\ind_E)(x)>\alpha/2$, where $M_1$ is the uncentered
horizontal interval operator and $M'$ the transverse cube
operator, taken as the identity for $d=1$. By Fubini their
weak $(1,1)$ constants are bounded in fixed dimension.
Choose a Borel representative of $E$. Its indicator is bounded
on every slice, and rational parameters suffice by openness
and continuity of the integrals. In fact the transverse cube
in the successful copy contains $x'$, so at each horizontal
coordinate in $TY$ its slice average is bounded by
$M'\ind_E(\cdot,x')$. Averaging over $TY\ni x_1$ gives the
claimed inequality. Put $H=M'\ind_E\le1$.
Discard $H\le\alpha/4$ before applying the horizontal weak
estimate. Since $|\{H>s\}|\lesssim_d |E|/s$, the resulting
cost is at most
\[
 \frac{C_d}{\alpha}\int_{\{H>\alpha/4\}}H
 \lesssim_d \frac{\log(e/\alpha)}{\alpha}|E|
 \le R\log(eR)|E|.
\]
\end{enumerate}
Pure cubes cost $O_d(|E|/\alpha)$ by weak type $(1,1)$.
For the first two cases take $n=1+\lceil\log R\rceil\ge2$ in
the lemma. In each case we test at $c/R$ for a fixed sufficiently small
$c>0$. As $1<p_n\le2$, the factor $c^{-p_n}$ is uniformly
bounded. Their combined cost is at most
$C_dn R^{p_n}|E|\lesssim_d R\log(eR)|E|$, since
$R^{1/(n-1)}\le e$. This proves the upper estimate in
\eqref{art:cutrate}, including for unattained suprema.

Conversely take any one of the prescribed $q>0$. At unit prototype
scale the input $3Y\times(0,1)^{d-1}$ gives averages at least $q$
on copies covering the open unit cube, by translations of size
at most $2h_m$. Keep a finite list covering half the volume or
more. All its copies lie in a fixed box. To exceed $\alpha$,
partition the union of this finite list by membership in the
copies and adjoin in every positive-volume atom the fraction
\[
         \theta_m=(\alpha-q)_+/(1-q)+y
\]
of the atom outside the input. This is less than one for large
$m$. Each old average $p\ge q$ becomes
$p+\theta_m(1-p)>\alpha$. Writing $V$ for the volume
of this finite union, the input has measure at most $3y+\theta_m V$,
while the output has measure at least $V\ge1/2$.
Rescale the finite configuration to its prescribed diameter.
The ratio is at least $1/(6y+\theta_m)$.
All constants in $B_m|G|\asymp(1-q)^{-1}$ are uniform in $q$
once the lower cutoff in $m$ has been met, so $y\to0$ at fixed $q$. Letting $m\to\infty$
at fixed $q$ gives infinity for $\alpha\le q$ and the lower
bound $(1-q)/(\alpha-q)$ for $\alpha>q$.
If $a_*>0$, take the supremum over available $q$. This works
when $a_*$ is attained, when $q\uparrow a_*<1$ without attainment
(including $\alpha=a_*$), and when $a_*=1$.
If $a_*=0$ all copies are cubes. Testing subsets of a single cube
of relative measure decreasing to $\alpha$ gives the same lower
bound $R=1/\alpha$. This proves both the threshold formula and
\eqref{art:cutrate}. Taking logarithms yields the stated limit.

Finally for bounded functions the short-interval oscillation is at
most $2a(r)\|f\|_\infty$ at all sufficiently small diameters.
There $a(r)\le1/2$, so all the $Y$ at each stage fit in one central
interval of length at most $C/B_m$. With this enlargement,
\eqref{artexp:allmom} at $n=2$ and the continuous approximation
argument of Theorem~\ref{artexp:main} control the other part
uniformly as the diameter shrinks. Cube differentiation covers the pure cubes.
This proves density.
\end{proof}

In particular for $r_1>r_2>\cdots\downarrow0$ and
$1/4\ge a_1\ge a_2\ge\cdots>0$ tending to zero, take
$\mathcal D=\{r_k\}$ and $a(r_k)=a_k$. The threshold for
diameters below $r$ is $a_{k(r)}$, where $k(r)=\min\{k:r_k<r\}$.
Thus no positive cutoff works at every level, although even the
global test at $1/2$ is finite. In detail, taking any $0<r$ and $\alpha=a_{k(r)}$ gives
an infinite constant even for the strict cutoff $\diam R<r$.
Taking all diameters gives finite constant at $1/2$ and infinite
constant at $a_1$. These are the respective negative answers to
Problems 1 and 2 of \cite[Section 3]{CutHP} for the uncentered
basis. The first also answers \cite[Problem 4]{Overview}. The centered example of \cite{CutHP}
has prescribed observers. Here every point of each region can use it.

\begin{corollary}[Ordinary differentiation at the prescribed thresholds]\label{cut:ri27}
For the basis constructed in Theorem~\ref{art:cut}, the largest
rearrangement-invariant class of integrable inputs differentiated
by the basis on the unit cube $Q_d$, with zero extension, is $L^\infty$ if $a(r)>0$ at
arbitrarily small available diameters, and $L^1$ otherwise.
In fact, for every essentially unbounded nonnegative decreasing
$h\in L^1(0,1)$ one equimeasurable $f\ge0$ satisfies
\[
 \sup_{\substack{x\in R\in\B\\\diam R=r}}\avg_R f=\infty
 \qquad(x\in Q_d,\ r\in\mathcal D,\ a(r)>0,\
                    r<\operatorname{dist}(x,\partial Q_d)).
\]
\end{corollary}
\begin{proof}
Use the rank construction of Corollary~\ref{artexp:heart} with
the same dense sequence. It gives one $f$ dominating
$\sup_k h(2^{k+1}|x_1-c_k|)$ a.e., independently of $x,r$. Take the right limit
at zero and extend $h$ by zero at arguments at least one.
Fix such $x,r$ and a prescribed $q>0$ at that diameter, using
$q=1/2$ if $a(r)=1$. The
central interval at stage $m$ has length
$y_m\asymp q B_m^{-1}/(1-q)\to0$ and relative mass $q$.
The placements in Theorem~\ref{artexp:main} apply since
$2h_m<y_m/10$ and $r\le1$. With $k=k(x,r)$ fixed they put the
whole short box inside $|u_1-c_k|<4y_m$ and the copy in the cube.
The averages are at least $q h(2^{k+3}y_m)\to\infty$.
If positive thresholds occur at arbitrarily small diameters, this excludes every
unbounded distribution. Bounded inputs differentiate by density
and uniform approximation by simple functions. In the other case
all sufficiently small members are cubes, and cube differentiation
applies.
\end{proof}

\begin{theorem}[Averaging over anchors at prescribed diameters]\label{cut:anchor27}
For the same construction let $P$ be the supremum over its
prototypes and available scales of the uniform-anchor averages
of $|f|$ defined in Section~\ref{artexp:section}. For
$D\subset\mathcal D$ nonempty restrict to diameters in $D$,
denoting the operator by $P_D$. Write
\[
 a_j=\sup\big(\{a(r):r\in D,\ 2^j\le r<2^{j+1}\}\cup\{0\}\big).
\]
In dimensions $d\ge2$, including infinite values,
\[
          \|P_D\|_{L^1\to L^{1,\infty}}\asymp_d
                          1+\sum_{j\in\mathbb Z}a_j^2 .
\]
Here the norm denotes the best constant in the weak inequality.
For $d=1$ it is comparable to one for all $D$.
\end{theorem}
\begin{proof}
All individual convolutions are continuous for $L^1$ inputs by
the continuity and compact support of their kernels, so arbitrary
suprema are measurable. Each kernel has mass one. Testing a
single kernel on expanding cubes gives a lower bound of one by
considering points farther from the boundary than the support radius
and sending the test level to one.

For a noncube copy at diameter $r$ write $y=y_m$, $L$ for its
scale and $q=y/|G|$. We have $r/\sqrt d\le L\le2r$ by the first
grid. Use the autocorrelation formula of
Theorem~\ref{artexp:main}. Split the first coordinate disjointly
as $Y$ and $X_m\setminus Y$. Before dilation the three terms
involving the latter set are bounded together by
\[
 C\bigl(\ind_{\{|u_1|<1\}}+B_m\ind_{\{|u_1|<h_m\}}\bigr)
                      \ind_{(-1,1)^{d-1}}(u').
\]
Indeed we may enlarge $X_m\setminus Y$ to $X_m$ in upper
bounds. By $2h_m<y/10$ each mixed term is
$O(y/(B_m |G|^2))=O(1)$ since $y\le |G|$ and $B_m |G|\gtrsim1$.
For the term with both coordinates in $X_m$ use
\eqref{artexp:corr}.
The dilates give a uniform weak bound as before since
$\sum B_m h_m<\infty$. Pure cubes also have a uniform bound.

The remaining self-intersection term after dilation is
\[
 K_Y(u)=\frac{q^2}{L^d y}
 \left(1-\frac{|u_1|}{Ly}\right)_+
 \prod_{i=2}^d\left(1-\frac{|u_i|}{L}\right)_+ .
\]
It is also a lower bound on the full kernel by inclusion.
On the line its convolution is bounded by twice the interval
maximal function. For $d\ge2$ and $2^j\le r<2^{j+1}$, its
convolution is bounded by $C_d a_j^2 M_1(A'_j |f|)$, where $A'_j$
is the centered transverse cube average of radius $4\cdot 2^j$ in
maximum norm. Indeed $L\asymp_d 2^j$ and only the first radius
$Ly$ needs to vary. Since $A'_j$ contracts $L^1$, slicing the weak
interval estimate and summing the exceptional measures gives the
upper bound.

For the reverse bound take any finite set of indices with $a_j>0$.
In each choose $r_j\in D\cap[2^j,2^{j+1})$ with $a(r_j)>a_j/2$
and an available $q_j>a_j/2$. At $a(r_j)=1$ choose $q_j=2/3$.
For a common sufficiently large $\lambda$, choose a stage with
\[
 y_m\asymp_d \frac{q_j^2}{\lambda r_j^d},
 \qquad y_m\le \frac{q_j^2}{2^{2d+2}\lambda r_j^d}.
\]
Indeed choose the first stage at which the latter bound holds. At fixed $q_j$ the lengths tend to zero and
$y_{m+1}/y_m$ is bounded below by an absolute positive constant
by the uniform comparison $y_m\asymp q_j B_m^{-1}/(1-q_j)$ in Theorem~\ref{art:cut}. The first
available stage can be excluded by increasing $\lambda$ on this
finite list. In particular minimality gives
$y_{m-1}>q_j^2/(2^{2d+2}\lambda r_j^d)$, proving the asserted
lower comparison even if the sequence is not monotone.
This choice is made separately for each index at the common level.
On the box
\[
 |u_1|<\frac{2^j y_m}{4\sqrt d},\qquad
 \frac{2^j}{8\sqrt d}<u_2<\frac{2^j}{4\sqrt d},\qquad
 |u_i|<\frac{2^j}{4\sqrt d}\quad(3\le i\le d)
\]
all tent factors exceed $1/2$ and $K_Y>2\lambda$.
The boxes are disjoint in the second coordinate and each has
volume $\gtrsim_d q_j^2/\lambda$. A single normalized indicator
of a sufficiently small ball about zero gives convolution above
$\lambda$ on all boxes by uniform continuity of these finitely
many even kernels. Summing the volumes and exhausting the indices
gives the lower bound.
\end{proof}

\begin{corollary}[Probability and mean limits]\label{cut:prob27}
For the full constructed basis set $D=\mathcal D$ in
Theorem~\ref{cut:anchor27}. For an actual member $A$ let $\mu_A$
denote normalized volume on $A$ and put
\[
 Z_{A,z}(x)=\int_A|f(x+y-z)-f(x)|\,d\mu_A(y).
\]
For every $f\in L^1_{\rm loc}$, almost everywhere for all $\eta>0$,
\[
 \lim_{\rho\downarrow0}\sup_{\substack{A\in\B\\\diam A<\rho}}
       \mu_A\{z:Z_{A,z}(x)>\eta\}=0.
\]
The same assertion with the probability replaced by
$\int Z_{A,z}(x)\,d\mu_A(z)$ holds for every such $f$ if and
only if $d=1$ or $\sum_{j<0}a_j^2<\infty$. When it fails, one
nonnegative compactly supported $L^1$ input has infinite upper
limit of the anchor means of its averages almost everywhere on
the unit cube.
\end{corollary}
\begin{proof}
On noncube members discard anchors in the image of the short box.
Their probability is $q\le a(\diam A)$, uniformly tending to zero
by Theorem~\ref{art:cut}. Use the original normalization on the
remaining anchors. For a nonnegative input the resulting kernel
is bounded by the $X_m$ self-intersection and mixed terms from
Theorem~\ref{cut:anchor27}. These and the pure cube kernels have a
common weak $(1,1)$ maximal bound. The restricted kernels are
continuous by translation continuity of the indicators in $L^1$,
so the associated maximal functions are measurable.
For a continuous approximant $v$ the remaining integral of
$Z_{A,z}(x)$ is bounded by the modulus of continuity of $v$
at $\diam A$, the restricted maximal function of $f-v$ and
$|f-v|(x)$. As in Theorem~\ref{artexp:main}, localize to
nested cubes and let the $L^1$ approximation error tend to zero.
The remaining integrals tend to zero uniformly in the members as
their diameters shrink, for almost every observer.
Markov's inequality and the discarded probability prove the
first assertion. To see measurability directly, replace $f(x)$ in
$Z_{A,z}$ by a free scalar $c$. For each $A,z$ the result is
continuous in $(x,c)$ by local translation continuity. Fatou
makes the strict exceedance probability lower semicontinuous,
as is its supremum over any family of $A$. Now substitute a Borel
representative $c=f(x)$. No measure on the set of diameters or
measurability of $a$ is required. When the stated condition
holds, apply the same approximation directly to the full kernels
at diameters less than one, using Theorem~\ref{cut:anchor27} with
that restriction.

Suppose $d\ge2$ and $\sum_{j<0}a_j^2=\infty$. For every $k\ge1$
use the disjoint boxes in the preceding proof, taking finitely
many indices $j<-k-2$. For a normalized indicator $g_k$ of a
small ball about zero, the anchor means exceed a common level
$\lambda_k>0$ on their union $E_k\subset(-1/2,1/2)^d$, with
\[
 \lambda_k |E_k|>3^d k(k+1)2^k.
\]
Indeed the product is bounded below by a fixed dimensional
multiple of the chosen partial sum, arbitrarily large in each
tail. All witnesses have diameter less than $2^{-k}$.

Periodize $g_k$ by summing over integer translations. On the
unit torus take $N_k=\lceil k/|E_k|\rceil$ shifts of $E_k$
covering all but $e^{-k}$ in measure, as in
Theorem~\ref{art:cut}. Sum the corresponding shifts of the
periodized input, multiply by $k/\lambda_k$ and restrict to
$(-1,2)^d$. The resulting function has integral at most
$3^d kN_k/\lambda_k<2^{-k}$. Its anchor means exceed $k$ on
the covered part of the unit cube because the translated tests
are preserved by periodization, and all displacements have
length below $2^{-k}$. Sum these nonnegative functions over $k$.
Since $\sum e^{-k}<\infty$, almost every point sees such means
for every sufficiently large $k$. Subtracting the finite point
value there also gives divergence of the mean oscillations.
\end{proof}

For example, take diameters $2^{-k}$, $k\ge1$. Thresholds
$1/(1+k)$ and $(1+k)^{-1/2}$ both give ordinary class $L^\infty$
and convergence in probability for every locally integrable input.
In each dimension at least two only the first choice gives
convergence in mean for every such input.

\section{Analytic domains and the exact Lorentz endpoint}\label{au:analytic}
We prove the lifting step here, starting from Lemma~\ref{masks}
and the product construction suggested in \cite{Structure}.
Goel \cite{goel} obtained the planar counterexample and posed
the higher-dimensional problem in Conjecture~11.3. The following
theorem gives the asserted examples in every $d\ge3$.
We choose one analytic domain at each stage, with control of its
diameter and of the mass in each initial cell.

\begin{theorem}\label{au:analyticmain}
For $d\ge2$ and $1<p<\infty$ there is an invariant density basis
$\B$ generated by countably many open topological balls with
real-analytic boundaries. Its halo satisfies $\Phi(t)\asymp t^p$
for $t>1$, even upon restricting to sets of any one prescribed
diameter, with constants independent of that diameter.
On $Q_d=(0,1)^d$ the largest rearrangement-invariant class of
integrable functions differentiated by $\B$ is $L^{p,1}$.
For every nonnegative decreasing $h\in L^1(0,1)\setminus L^{p,1}$
there is an equimeasurable $f\ge0$ on $Q_d$ such that
\[
 \sup_{\substack{x\in R\in\B\\ \diam R=r}}\avg_R f=\infty
 \qquad(x\in Q_d,\ 0<r<\operatorname{dist}(x,\partial Q_d)).
\]
\end{theorem}
Inputs on the cube are extended by zero. The last assertion
implies infinite upper derivative at every interior point.
The topological balls need not be convex.

\begin{proof}
\emph{The planar indicator estimate.}
Use the notation of Lemma~\ref{masks}, so $q=p/(p-1)$ and $n>q$.
We first control observers anywhere in $T\Omega_m$ when the
test uses only $TR_m$. Let $0<\beta\le1$ and $0<|E|<\infty$.
Take a finite nonempty list satisfying
$|E\cap TR_m|>\beta |TR_m|$, with $m=m_T$.
Set $U=\bigcup_T T\Omega_{m_T}$ and $e=|E|/|U|$.
For $0<e<1$ choose $k\ge0$ so $w_{k+1}<e\le w_k$.
Since $|R_m|\asymp b^{-m}$ and
$\sum_a b^aF_{m,a}=b^m\ind_{R_m}$ a.e., the common weights give
\[
 \begin{aligned}
 \beta|U|&\lesssim\sum_T\omega_T b^{m_T}|E\cap TR_{m_T}|
          =\int_E\sum_a b^aH_a\\
 &\lesssim |U|\left(e^{1-1/n}\sum_{a\le k}b^a w_a^{1/n}
                   +\sum_{a>k}b^a w_a\right)
 \lesssim |U|e^{1/p}.
 \end{aligned}
\]
The first sum uses H\"older and the second uses the first moment.
As $e\asymp b^{-qk}$, the two terms are bounded by constants
times $e^{1-1/n}b^{k(1-q/n)}$ and $b^{k(1-q)}$, respectively.
Thus $|U|\lesssim\beta^{-p}|E|$, also immediate for $e\ge1$.

For the added part, $|E\cap T(\Omega_m\setminus R_m)|>
\beta b^{-m}L_T^2$ implies $\beta<b^{-m(q-1)}$.
Hence $\beta^{p-1}<b^{-m}$ and $E$ has density greater than
$\beta^p$ in $TQ$, where $Q=(0,1)^2$. The square weak estimate
controls the union of all these squares by $C\beta^{-p}|E|$.
It follows that the family of all copies of any open
$G_m\subset\Omega_m$ with $|G_m|\gtrsim b^{-m}$ has indicator
bound $C\alpha^{-p}$ at level $0<\alpha<1$. Indeed each
successful copy forces one of the preceding two tests with
$\beta=c\alpha$ for sufficiently small fixed $c>0$, and its
entire observation set is covered. Pass from finite lists to open
unions as in Section~1.

\smallskip\noindent\emph{The conformal exhaustion used below.}
We give the mapping argument so that no regularity hypothesis on
a planar boundary is implicit. On a bounded simply connected
plane domain $\Omega$ fix $a\in\Omega$ and maximize $|F'(a)|$
among injective holomorphic maps to the disk taking $a$ to zero.
A small affine map is admissible. The supremum is finite by
Cauchy's estimate. A maximizing sequence has a locally uniformly
convergent subsequence by the same estimates on compact disks
and diagonal extraction. The limit maps into the open disk by
the maximum principle and is injective. Indeed if two distinct
points have the same image, subtract the value at the first and
use a small circle about the second on which the limit difference
does not vanish. The winding number about zero is positive and
unchanged under sufficiently small uniform perturbation, giving
a second zero for the approximants. The limit is nonconstant
since its derivative at $a$ realizes the positive supremum.
If it omits $\xi$ in the disk, apply the automorphism
$w\mapsto(w-\xi)/(1-\bar\xi w)$ and take a holomorphic square root.
This exists since the logarithmic derivative has a primitive
by simple connectivity. The root is injective. Returning its
value at $a$ to zero by another disk automorphism increases the
derivative modulus by $(1+|\xi|)/(2\sqrt{|\xi|})>1$, a contradiction.
The inverse map from the disk is holomorphic with nonvanishing
derivative by local power series and injectivity. The images of
concentric disks with radii tending to one therefore give an inner
exhaustion by disks with regular analytic boundaries.

\smallskip\noindent\emph{Analytic domains retaining mass.}
Inside each $\Omega_m$ choose a simply connected analytic Jordan
domain $G_m$ missing less than half the area of $R_m$ in each
initial square, measured separately in that square. Here is a
construction. In every surviving terminal square take a slightly
smaller closed concentric square, retaining at least three quarters
of its area. Join these finitely many disjoint squares inside
$\Omega_m$ by a tree of thin polygonal strips. More explicitly,
start from one square and run a polygonal path in the open
connected set to an unjoined square. Perturb for transverse edge
crossings avoiding vertices, erase loops and trim between the last
exit from the joined polygon before the first arrival at an unjoined
square and that arrival. The resulting simple arc avoids all other
squares. Straighten its ends normally in small edge neighborhoods
and thicken it sufficiently little to attach on just two boundary
intervals. Compactness away from the ends gives positive clearance.
For precision, take pairwise disjoint small polygonal neighborhoods
of the finitely many bends, meeting only the incident segments.
Between them take narrow rectangles on the straight portions.
At each bend connect the two transverse ends in their boundary
order by a polygonal strip. This can be done by splitting the
bend along its angle bisector into two trapezoids, after removing
any redundant straight vertices. Take the width small enough that
nonadjacent pieces are disjoint. The strip is a closed rectangle
up to a homeomorphism carrying its short ends to the prescribed
attachment intervals. Attaching it to two disjoint polygonal disks
gives a polygonal disk. Indeed each disk can be mapped to a square
with its attachment a whole side, matching the parametrization of
the strip. To prescribe the boundary map, transport to a round disk
and extend the resulting circle homeomorphism radially. Gluing the
three maps along their common sides gives a homeomorphism onto a
rectangle by compactness. Iterate. Retain slightly smaller compact squares
still containing more than half the original area. By a Riemann
map onto the polygon interior, the image of a concentric disk of
radius sufficiently close to one contains them all. Its boundary
is regular analytic by univalence on a neighborhood of that disk.
The preceding homeomorphisms carry the exterior polygonal
boundary to the boundary of the rectangle, so the interior is
simply connected as required by the conformal exhaustion.

By balance $|P\cap G_m|\gtrsim b^{a-m}|P|$ on every initial
cell $P$ in band $I_a$, and $|G_m|\asymp b^{-m}$. For $d=2$
take $A_m=G_m$. For $d>2$ put $Q'=(0,1)^{d-2}$ and map the
product of the disk with $(-1,1)^{d-2}$ onto $G_m\times Q'$
by a conformal map in the plane and coordinatewise affine maps.
Take the images of the sets
\[
 |z|^{2j}+\sum_{i=1}^{d-2}y_i^{2j}<(1-1/j)^{2j},\qquad j\ge2 .
\]
These open norm balls are homeomorphic to Euclidean balls by
radial rescaling. Their closures are compact in the parameter
domain. Their boundaries are regular analytic levels, since the
gradient is nonzero there, and the product map is an analytic
diffeomorphism near each closure. They increase to the full product
by monotonicity of the $\ell^{2j}$ norms. Choose a single image
$A_m$ retaining at least half the volume of $(P\cap G_m)\times Q'$
for every initial cell $P$. Require also that it contain points
within $\rho_0$ in maximum norm of both opposite corners
$0,\mathbf1$ of $Q_d$. This is possible by the planar retention
in both corner cells and the finite number of requirements.

Omitting the factor $Q'$ when $d=2$, we have in every dimension
\begin{equation}\label{au:ret}
 \begin{aligned}
 |A_m\cap(P\times Q')|&\gtrsim b^{a-m}|P|,\qquad
 |A_m|\asymp b^{-m},\\
 \frac{|A_m\cap(I_a\times Q')|}{|A_m|}&\gtrsim
 b^a w_a=w_a^{1/p}\quad (0\le a\le m),\\
 (1-2\rho_0)\sqrt d&\le\diam A_m\le\sqrt d .
 \end{aligned}
\end{equation}
Here $\rho_0=\rho_0(m)<l_m/1000$. The upper volume bound
follows from containment in $G_m\times Q'$. For the lower bound
sum over all initial cells and use the retained half in each.
In particular $|A_m|\ge |G_m|/2$ also in the product construction.
The band estimate follows by
summing over its initial cells, using $|I_a|\asymp w_a$.
The diameter estimate follows from the two corner points, which
in the plane exist by retention alone.

\smallskip\noindent\emph{The halo in dimension $d$.}
Take all translates and positive dilates of the $A_m$.
In dimensions $d>2$ the maximal operator on indicators is
bounded by $2M_{\rm plane}M'$, applied to the same indicators,
where $M_{\rm plane}$ uses all copies of $G_m$ in the first two
variables and $M'$ uses transverse cubes. Indeed each member lies
in the corresponding product of at most twice its volume, and
both projections of every observer belong to the corresponding
factors. More explicitly, for $x=(x_{\rm pl},x')$ in a copy
enclosed by $V\times W$ and $f=\ind_E$, the average is at most
\[
 2\avg_{V}\bigl(u\mapsto \avg_{W}f(u,\cdot)\bigr)
 \le 2\avg_{V}M'f(\cdot,x')\le 2M_{\rm plane}(M'f)(x).
\]
These slice operators are measurable. Use Borel representatives
and rational translations and positive rational dilations of
the countable generators. An open set containing the observer
continues to do so under small parameter changes, and the
integrals are continuous by $L^1$ continuity of translations
and dilations of the set indicator and local absolute continuity
of the input integral. The former follows by continuous compact
approximation. For each fixed transverse point, the domination
of the slice integral holds for a.e.\ planar variable, since the
transverse cube in the witness is itself admissible. Integration
over the planar member then gives the product estimate.

We record a useful consequence of an indicator estimate
$|\{M\ind_E>v\}|\le C v^{-p}|E|$ for $v>0$.
For any finite-measure output set $F$, integration of
$\min(|F|,Cv^{-p}|E|)$ in $v$ gives
$\int_F M\ind_E\lesssim |F|^{1-1/p}|E|^{1/p}$.
Taking the layer cake before the supremum yields, by Tonelli
for the countable parameter families described above,
\begin{equation}\label{au:lorentz25}
 \int_F M H\lesssim |F|^{1-1/p}
          \int_0^\infty |\{|H|>u\}|^{1/p}\,du .
\end{equation}
To justify this for general $H$, first use bounded Borel inputs
$\min(|H|,N)\ind_{[-N,N]^d}$, for which every slice is locally
integrable. Take a Borel representative throughout. Monotone
convergence gives the claim since increasing limits commute with
the supremum. For the slice operators a change on a null set has
no effect on almost every slice by Fubini.

For $d>2$ first integrate the planar indicator estimate in the
transverse variable. This gives the same indicator estimate on
$\R^d$ for $M_{\rm plane}$, so \eqref{au:lorentz25} applies
directly in dimension $d$. For
$H=M'\ind_E$ one has $H\le1$ and $|\{H>u\}|\lesssim |E|/u$
by the transverse cube estimate. Since $\int_0^1 u^{-1/p}du<\infty$,
taking $F$ inside superlevels proves $\Phi(t)\lesssim t^p$.
For $d=2$ this was already proved for the $G_m$.

For the reverse bound write $O=(0.86,0.94)^2$.
For every $x\in O\times Q'$ choose $z\in A_m$ with
$\|x_{\rm pl}-z_{\rm pl}\|_\infty\le 2\rho_0$, where the
subscript denotes planar projection. Indeed $O\subset I_0$,
so use an initial cell whose closure contains $x_{\rm pl}$
and \eqref{au:ret}. The translate $x-z+A_m$ sends the last band
into $(-2l_m,2l_m)^2\times(-1,2)^{d-2}$. This test set has volume
$\asymp w_m$, and the translated average of its indicator is at
least $c w_m^{1/p}$. For large $t$ choose the largest $m\ge1$
with $c w_m^{1/p}>1/t$. The ratio of successive $w_m$ is fixed,
so the halo ratio is $\gtrsim t^p$. All witnesses are translates
of one member. A common rescaling of test and witnesses therefore
gives the same estimate at any prescribed diameter. A single
member gives the lower bound $t$ on the remaining bounded range.

\smallskip\noindent\emph{Divergence at each diameter.}
Take a dense sequence $c_k$ in $(0,1)^2$, indexed by $k\ge1$.
Extend $h$ by zero on $[1,\infty)$ and by its right limit at zero.
On $Q_d$ put
\[
 g(y)=\sup_{k\ge1}h(2^k\,4\|y_{\rm pl}-c_k\|_\infty^2).
\]
For every positive level the $k$th term covers at most $2^{-k}$
times the corresponding superlevel measure of $h$, since a positive-level
superlevel of $h$ of length $v$ gives a planar square of side
$\sqrt{v\,2^{-k}}$ before restriction to the cube. Thus $g^*\le h$ a.e. By the rank construction
in the proof of Corollary~\ref{artexp:heart}, choose a uniform
$U$ on the cube with $g=g^*(U)$ a.e., changing infinite values
on a null set if necessary. Then $f=h(U)$ has the
required distribution and dominates $g$ a.e.

Fix $x\in Q_d$ and $0<r<\operatorname{dist}(x,\partial Q_d)$.
Put $s=r/\sqrt d$, $s_m=r/(\diam A_m)$.
The open square $x_{\rm pl}-s(0.88,0.92)^2$ lies in $(0,1)^2$,
so choose $c_k$ in it.
This choice is independent of $m$. By \eqref{au:ret},
$1-2\rho_0\le s/s_m\le1$, so
$(x_{\rm pl}-c_k)/s_m\in O$. Choose $z_m\in A_m$ whose planar
projection is within $2\rho_0$ of this vector in maximum norm.
Then $R_m^x=x+s_m(A_m-z_m)$ contains $x$, has diameter exactly $r$
and lies in $Q_d$. The planar projection of the image of band $a$
lies within $s_m(l_a+2\rho_0)\le 2s l_a$ of $c_k$ in maximum norm,
since $\rho_0<l_m/1000\le l_a/1000$. Consequently
\[
 \avg_{R_m^x} f\gtrsim
 \sum_{a=a_0}^m w_a^{1/p} h(20\cdot 2^k s^2 w_a).
\]
Indeed $4(2s l_a)^2\le20s^2w_a$, and the mass fractions are
given by \eqref{au:ret}. Choose $a_0$ with
$v_a=20\cdot 2^k s^2 w_a<1$ thereafter.
Since $v_{a+1}/v_a=b^{-q}$, monotonicity gives
\[
 \int_{v_{a+1}}^{v_a} h(v)v^{1/p-1}\,dv
       \lesssim_p v_{a+1}^{1/p}h(v_{a+1}).
\]
Summing for $a_0\le a<m$ bounds the integral from $v_m$ to
$v_{a_0}$ by a fixed multiple of the sum in the average estimate
above, since $v_{a+1}^{1/p}=(20\cdot 2^ks^2)^{1/p}w_{a+1}^{1/p}$.
The integral near zero diverges, so the displayed averages tend
to infinity. The function $f$ is independent of $x$ and $r$.

\smallskip\noindent\emph{The positive endpoint.}
Apply \eqref{au:lorentz25} to $M_\B$, taking $F$ inside a
superlevel set and exhausting it by bounded subsets. This gives
\[
 |\{M_\B f>\lambda\}|^{1/p}\lesssim
       \lambda^{-1}\int_0^\infty|\{|f|>u\}|^{1/p}\,du .
\]
For an input on $Q_d$ the integral on the right tends to zero
on $(|f|-N)_+$ as $N\to\infty$. The bounded truncations admit
continuous approximants with common compact support, bounded
uniformly for fixed $N$, converging in measure. The same integral
of the error tends to zero by dominated convergence. Combining
the two approximations uses
$\{|u+v|>a\}\subset\{|u|>a/2\}\cup\{|v|>a/2\}$.
For a continuous approximant $u$ the limiting upper oscillation
of $f$ is bounded by $M_\B(f-u)(x)+|f-u|(x)$.
Both terms tend to zero in measure, proving differentiation.
The argument applies on each bounded cube by rescaling, so
localization gives the density assertion for all indicators.
By equimeasurability the divergent realization excludes any
larger rearrangement-invariant class as defined in Section~1.
\end{proof}

For a native counterexample take
$h(v)=v^{-1/p}/\log(e/v)$ on $0<v<e^{-p}$ and zero elsewhere.
Here $\log(e/v)>p$, so $h$ is decreasing on that interval.
With $u=\log(e/v)$ the $L^p$ integral becomes
$\int_{p+1}^\infty u^{-p}\,du<\infty$, while the $L^{p,1}$
integral becomes $\int_{p+1}^\infty u^{-1}\,du=\infty$. The equimeasurable
input is native since $\Phi(t)\asymp t^p$ above one.
In particular the convex test function $\Psi(t)=t^p$ on all
of $[0,\infty)$ satisfies
$|\{M_\B\ind_E>\alpha\}|\le C\Psi(1/\alpha)|E|$
for this basis with a finite $C$. The corresponding weak
$(p,p)$ estimate would give differentiation on $L^p$ by
continuous approximation and therefore fails. This gives a
negative instance of \cite[Conjecture 1]{hag}, as already
illustrated by Goel's planar example. A hypothesis with coefficient
one and a gauge linear up to one, as discussed in \cite{Convex},
imposes a separate normalization which this argument does not give.

This also answers the translation-invariant question in the
last paragraph of \cite{hag}, even when dilation invariance is
required to fail. Take all translates of just the positive
rational dilates of the countably many generators. The possible
diameters are countable, so the family is not closed under all
dilations. For any original witness $u+sA_m$ through $x$,
the condition $(x-u)/s\in A_m$ persists near $s>0$ by openness.
On a compact interval of nearby scales the copies lie in a common
bounded box. Their indicators vary continuously in $L^1$ by
continuous approximation, so the integrals of any locally
integrable input vary continuously by absolute continuity of
the integral. The volumes $s^d|A_m|$ vary continuously as well.
Thus every strict average test persists at some positive rational
scale, also under a strict upper diameter cutoff. The converse
inclusion is immediate. The strict superlevel sets, the halo
and the upper derivatives are therefore unchanged, while density
is inherited by restriction. The rational subfamily has arbitrarily
small members through every point. The assertion at every exact
diameter concerns the fully invariant family.

\section{A logarithmic halo with divergent native averages}\label{log31:sec}

We prove the logarithmic alternative of Goel's
\cite[Question~11.2]{goel}. This is the exponent-one case of
\cite[Theorem~12.1 and Corollary~12.6]{Boundary}. We include the
construction, treating all dimensions together. The logarithm in
the indicator estimate comes from taking moments of increasing
order. The divergent averages come from a harmonic sum over columns
whose contributions cannot all be large at one indicator level.

\begin{theorem}\label{log31:main}
For every $d\ge1$ there is an invariant Busemann--Feller density
basis of finite unions of bounded open boxes with
\[
 \Phi(t)\asymp_d t(1+\log t)\quad(t>1).
\]
There is a nonnegative compactly supported $f$ such that
\[
 \int_{\R^d}f(1+\log^+ f)<\infty,\qquad
 \lim_{\rho\downarrow0}\ \sup_{\substack{x\in R\in\B\\\diam R<\rho}}
                  \avg_R f=\infty\qquad (x\in[0,1]^d).
\]
\end{theorem}

\subsection{The arrays}
Set $b=3/2$. Construct two families separately. In the first,
one stage for each $N=2,4,8,\ldots$ has $N$ rows and $N$ columns.
Choose integers $\ell_j$ in order, continuing the order across
stages. For each column and the next require
\begin{equation}\label{log31:gaps}
 D=\lceil\log_bN\rceil,\qquad \ell_j\ge b^{D+2},\quad
 N\ell_j\le b^{\ell_j/12},\quad \ell_{\rm next}>4N\ell_j .
\end{equation}
For the second family take $N=1$, $D=0$ and one column of
length $\ell_1=2k$ at each sufficiently large integer $k$,
omitting the last spacing requirement. Both families can begin
above any fixed length. Put
\[
 d_{ij}=1+((i-j)\bmod N),\quad
 a_{ij}=\lfloor\log_b(N\ell_j/d_{ij})\rfloor,\quad
 M=1+\max_{i,j}a_{ij},\quad B=b^M .
\]
Thus $D<a_{ij}<M$. Each row and column of the ranks $(d_{ij})$
is a permutation of $1,\ldots,N$.

Use nested dyadic grids of $(0,1)$, beginning with mesh one
in each family. At each step refine every parent, including
discarded cells, to mesh less than $1/1000$ of the preceding
mesh. Pair adjacent children within each parent. A mask is the
union of the open child intervals marked one, using independent
uniform choices of $(1,0),(0,1),(1,1)$ on the pairs before
selection. In each stage take the masks in this order.
For $h=1,\ldots,D$ take a common $S_h$ followed by $X_{i,h}$
for every row in succession. Then for each column $j$ take
$\ell_j$ common masks $Y_{j,l}$. Finally for $h=D+1,\ldots,M$
take all $X_{i,h}$ in succession. Define
\[
 P_i=\bigcap_{h\le D}X_{i,h},\quad X_{i,>a}=\bigcap_{h>a}X_{i,h},
 \quad Y_j=\bigcap_lY_{j,l},\quad E_j=Y_j\cap\bigcap_{h\le D}S_h ,
\]
where empty intersections mean $(0,1)$. Our prototypes are
\[
 G_i=X_{i,>0}\cup\bigcup_j(E_j\cap X_{i,>a_{ij}}),\qquad
                    G_i\times(0,1)^{d-1}.
\]
The basis $\B$ consists of all translates and positive scalar
dilates of the latter prototypes from both families, omitting
the transverse factor when $d=1$. Stage indices on the masks
and parameters are suppressed.

At global step $p$ of a family require the marked fraction in
each parent to be within the factors $1\pm2^{-p-4}$ of $1/b$.
Then any $k$ later masks have joint relative mass comparable to
$b^{-k}$ in any earlier cell, by multiplying the bounds in order.
In particular, with absolute constants,
\begin{equation}\label{log31:mass}
 \begin{aligned}
 |E_j|&\asymp b^{-D-\ell_j},&
 B|E_j\cap X_{i,>a_{ij}}|&\asymp b^{a_{ij}}|E_j|,\\
 B|G_i|&\asymp 1,&
 \left|\bigcup_iP_i\right|&\gtrsim1.
 \end{aligned}
\end{equation}
Indeed $\sum_j b^{a_{ij}}|E_j|\lesssim\sum_j\ell_j b^{-\ell_j}
\lesssim1$. The last bound follows by Cauchy--Schwarz from
$|P_i|\asymp b^{-D}$ and $|P_i\cap P_{i'}|\lesssim b^{-2D}$
for $i\ne i'$.

\subsection{Two simultaneous requirements on the masks}
For horizontal maps $T(y)=u_T+L_Ty$, $L_T>0$, put
\[
 \Delta(T,T')=\frac{\max(|u_T-u_{T'}|,|L_T-L_{T'}|)}
                         {\max(L_T,L_{T'})}.
\]
For each stage, of $J_0$ mask steps, fix
\[
 n_*=\lceil10B\rceil,\quad
 \tau=\left(\sum_{h=0}^M b^h\right)^{-1},\quad
 K=\lceil1/\tau\rceil,\quad
 \lambda=\frac{\tau}{100K(J_0+1)}.
\]
The following requirements are imposed as each grid is chosen.
All parameters in this display are fixed before the first mesh
of the stage, even though a moment order will be chosen later.

\smallskip\noindent\emph{Products.}
Given at most $n_*$ maps, take in each position the indicator
of $T(0,1)$ times any product of distinct earlier normalized
masks $(b\ind_X)\circ T^{-1}$ on that map. At global step $p$
let $\sigma$ be the preceding mesh. Insert the new normalized
mask in any nonempty subset of positions whose maps are pairwise
separated by $\Delta\ge\lambda\sigma/16$. Require the integral
of the product over the line to change by at most
\begin{equation}\label{log31:prod}
                         2^{-p}\sigma L_* ,
\end{equation}
where $L_*$ is the largest scale of an inserted position.

\smallskip\noindent\emph{Stopped sums.}
In a single row use at most $K$ maps with
$(u_T,L_T)\in[0,1]\times[1,2]$. At each $z\in[0,3]$ run
the following separate processes. The table gives the initial
weight of each map and the masks used in that process, in order.
Write $A_0=2000$.
\[
\begin{array}{c|l}
 A_0\tau\ind_{T(0,1)}(z) & X_{i,h},\ 1\le h\le M\\
 A_0\tau\ind_{T(0,1)}(z) & S_h,\ 1\le h\le D\quad(D>0)\\
 A_0 b^{a_{ij}}\tau\ind_{TE_j}(z)&
           X_{i,h},\ a_{ij}<h\le M\quad\text{one process per }j
\end{array}
\]
The last line starts after the column masks are known.
Stop permanently upon the total reaching one, including at
initialization. At a live step group inverse images $T^{-1}z$
by the current child, ignoring zero weights. With $A_r$ the
incoming weight in child $r$, multiply each weight there by
$bX_r(1+\kappa A_r)$, where $X_r$ is its bit and
$\kappa=1/64$. Use half-open cells for bookkeeping. Record
$\psi(\min(1,\text{total}))$ with $\psi(u)=u-u^2/8$.
A stopped record stays at $7/8$. Require the integral of the
record to increase at each used step by at most
$\tau/((N+2)M)$.

\smallskip\noindent\emph{Simultaneous choice.}
Conditional on earlier decisions take the new mesh
$\rho\downarrow0$. For a live process with incoming total $x<1$
the new total $Y$ is at most $b(1+\kappa)<2$, has mean
$x+\kappa\sum_r A_r^2$ and variance at least
$\sum_r A_r^2/4$, since a pair of normalized bits has covariance
matrix with diagonal $1/2$ and off-diagonal $-1/4$.
Indeed the least eigenvalue is $1/4$ and the coefficients
$A_r(1+\kappa A_r)$ are at least $A_r$. Since $\psi$ is
increasing and $1$-Lipschitz on $[0,2]$, the expected record is at most
\[
 \E\psi(Y)=\psi(\E Y)-\operatorname{Var}(Y)/8
 \le\psi(x)+(\kappa-1/32)\sum_r A_r^2\le\psi(x).
\]
Integrate this pointwise estimate.

For \eqref{log31:prod} normalize a largest inserted map to the
identity. The old product on $(0,1)$ has height and number of
constant intervals bounded by constants $H,F\ge1$ fixed before
this step. Indeed each earlier grid contributes at most its
number of endpoints per position, even on an arbitrarily small
image. The old product vanishes off the intersection of the
inserted image intervals. Split it into its constant pieces and
bound each coefficient by $H$. Thus it suffices to integrate the
product of the inserted multipliers minus one over the intersection
of their image intervals with any interval in $(0,1)$, at tolerance
$2^{-p}\sigma/(HF)$. Only inserted maps remain in this test.
In the coordinates of the larger of two
inserted maps write the other as $v+sy$, $s\le1$. A shared
bit pair at $y$ requires $|(1-s)y-v|\le2s\rho$, hence
$1-s\ge\lambda\sigma/32$ for sufficiently small $\rho$ by
separation. The exceptional length is $O(\rho/(\lambda\sigma))$,
also in the largest coordinates. Off all pairwise exceptions
the inserted product has expectation one on the intersection,
so the bias tends uniformly to zero.

Changing a single pair affects the stopped integral by at most
$4K\rho$ and the raw product integral by at most
$2n_* b^{n_*}\rho$. Indeed only the images of that pair under
the tested maps matter. There are $1/(2\rho)$ pairs, so the sum
of squared sensitivities is $O(\rho)$ for either test, with
constants allowed to depend on the step. The bounded differences argument in the proof of
Lemma~\ref{masks} gives deviation probability at most
$2\exp(-c/\rho)$ for each fixed positive tolerance. For the
product test, inserted maps meeting the unit interval have
$|u_T|\le1$ and $L_T\le1$. For both tests divide the bounded
parameter and interval endpoint ranges into boxes of side $\rho^2$.
There are polynomially many boxes. Choose one admissible list per
occupied box before sampling the current bits. For the product
tests make the choice among the separated inserted lists with
the fixed largest map normalized to the identity. Each of $O(1/\rho)$ image grid endpoints moves by
$O(\rho^2)$, and all previous grids are nested. Off the
resulting strips the entire stopping histories agree, so the
rounding errors are $O(\rho)$. Use a union bound with bias and
rounding errors each below one quarter of the required tolerance.
For mass balance, in each of the finitely many parents
the marked proportion is the average of independent bounded
pair proportions of mean $1/b$. Its variance is at most the
reciprocal of the number of pairs, so the fixed tolerance holds
simultaneously on all parents with probability tending to one. We can therefore fix successful masks at
every step, with no subsequent changes.

\subsection{Weights controlling close copies}
Fix one stage and row. Denote by $\rho_{i,h}$ the mesh of
$X_{i,h}$ and set $r_h=\lambda\rho_{i,h}$. Take a nonempty
finite list of arbitrary length with $(u_T,L_T)\in[0,1]\times[1,2]$
and put $V=|\bigcup_T TG_i|$. We first construct a probability $\mu$
on this list with
\begin{equation}\label{log31:potential}
 V\left(1+\sum_{h=1}^M b^h\mu(B_\infty(x,r_h/2))\right)
 \lesssim 1\qquad(x\in\R^2),
\end{equation}
using closed parameter balls in the maximum norm.

Starting at zero, add mass $\tau$ at a listed parameter whose
potential for the kernel
$1+\sum_h b^h\ind_{\{\|x-y\|_\infty\le r_h\}}$
is below one, until none exists. At most $K$ additions occur
and no parameter repeats, because its own mass gives potential
one. Also, once the total reaches one the constant part
of the kernel prevents any further addition. Write $s$ for the
resulting total. The double integral
of the kernel increases by at most $3\tau$ per addition, so at
least $s/2$ of the mass has final potential at most six.
Restrict to those atoms and normalize. For every $x$ a nearest
retained atom has distance at most $r_h/2$ if that ball is
occupied, so its $r_h$-ball covers all the retained atoms there.
This gives \eqref{log31:potential} once $V\lesssim s$.

Assume $s<1/2$, since $V\le3$. Use the stopped tests only on
the list of at most $K$ added maps, before restriction to atoms
of potential at most six. For every added map discard the
images of strips within five times $\lambda$ times the mesh of
the endpoints of every grid of this stage, including two-sided
strips at zero and one. Their total length
is at most $40KJ_0\lambda\le\tau$. At a remaining $z\in TG_i$
the target $T$ may be absent from the additions. Write $s_h$
for the added mass within $r_h$ of $T$. Termination gives
$\sum_h b^hs_h\ge1/2$. These neighbors have inverse images
within $4r_h$ of $T^{-1}z$, so they agree with the target in
every cell through the step $X_{i,h}$.

Suppose a process has not stopped. Trace the target through
its designated successful levels. Let $R$ be the product of
its correction factors so far, initially one, using the
actual incoming totals of the additions in its cells.
If the current target cell has incoming total $A$, the new
product $R'=R(1+\kappa A)$ satisfies
\[
 R^{-1}-(R')^{-1}\ge\frac{\kappa A}{(1+\kappa)R}.
\]
For $T^{-1}z\in X_{i,>0}$ the first process has
$A\ge A_0 b^{h-1}s_h R$ at level $h$, because all the neighbors
just counted followed the same successful cells and corrections
up to this step. The sum of the reciprocal decreases would
exceed one. Hence a stop occurs.

Otherwise $T^{-1}z\in E_j\cap X_{i,>a}$ for some $a=a_{ij}$.
One of the ranges $h\le D$, $D<h\le a$, $h>a$ contributes at
least $1/6$ to $\sum_h b^hs_h$. In the first range use the
common process, since $S_h$ precedes $X_{i,h}$. In the last
range use the column process, whose initial factor $b^a$
restores the missing levels. In each case the same bound for
$A$ holds at the indicated levels and
$\kappa A_0/(6b(1+\kappa))>1$. In the middle case
$3b^as_{D+1}\ge1/6$. All these neighbors agree on $E_j$,
which precedes $X_{i,D+1}$, forcing an initial stop of the
column process.

Thus at least one final record equals $7/8$ on the covered
set outside the strips. The sum of initial integrals is
$O(s(2+\sum_j b^{a_{ij}}|E_j|))=O(s)$ by
\eqref{log31:mass}, and there are at most $(N+2)M$ used steps
over the processes. We obtain $(7/8)(V-\tau)\lesssim s+\tau$,
proving $V\lesssim s$ since $s\ge\tau$.

Now take any finite list from one family in dimension $d$.
Use $T$ as a label including the stage, row and transverse
cube $Q'_T$ of side $L_T$, so the output region is
$TG_i\times Q'_T$ and its enclosing cube is
$I_T=T(0,1)\times Q'_T$. Write $U$ for the output union.
Group by stage, row, dyadic $D_0\le L_T<2D_0$ and lower
corners of $I_T$ in $D_0(k+[0,1)^d)$ for $k\in\mathbb Z^d$.
Assign each point of $U$ to its first covering block in a
fixed order. For a block of assigned volume $W$, normalize
by subtracting $D_0 k$ and dividing by $D_0$. In the resulting
horizontal list $W/D_0^d\le 3^{d-1}V$.
Take \eqref{log31:potential} on that list and choose one lift
per distinct horizontal parameter. Give each chosen lift
weight $\omega_T=W\mu(T)/L_T^d$ and every other entry weight zero.
Thus $\sum_T\omega_TL_T^d=|U|$.

For two labels in the same stage and row with intersecting
transverse cubes set
\[
 C(T,T')=\sum_{h=1}^M b^h\ind_{\{\Delta(T,T')<r_h/16\}},
\]
and otherwise set $C(T,T')=0$. In dimension one transverse
conditions are vacuous. Then
\begin{equation}\label{log31:charge}
                   \sum_T\omega_T C(T,T')\lesssim_d1 .
\end{equation}
Indeed the scale ratio is between $15/16$ and $16/15$
whenever a charge is nonzero. The horizontal distance condition
and the transverse intersections allow only boundedly many bins
relative to $T'$. In one such bin $\max(L_T,L_{T'})/D_0\le32/15$,
so the normalized horizontal parameters counted at $h$ are
within $r_h/2$ of the same normalized $T'$ for all $h$.
The contribution is at most $W/D_0^d$ times the sum of weighted
ball masses in \eqref{log31:potential}, hence is $O_d(1)$.

Let $J_T$ be the concentric twentyfold enlargement of $I_T$.
Whenever $H\ge0$ and $\int H\le A|U|$, one can discard blocks
costing at most $|U|/8$ in $\sum\omega_TL_T^d$ and obtain
\begin{equation}\label{log31:prune}
                      \avg_{J_T} H\lesssim_d A
\end{equation}
on the rest. Indeed each $J_T$ contains its whole block's
assigned set. Apply the cube weak bound to $H$ at a sufficiently
large multiple of $A$ and use disjointness. The case $A=0$
is immediate.

\subsection{Private and common moments}
Fix an integer $3\le n\le\min_T n_*(T)$.
We estimate sums $\sum_T\omega_T f_T$ where $f_T$ is a positive
scalar times $\ind_{I_T}$ times a product of normalized
horizontal masks on map $T$ in their grid order. Constants
below may depend on $d$.

Expand the $n$th power, placing a smallest scale first at a
cost of at most $n$. Put $r=L_{T_1}$ and $J=J_{T_1}$. Consider
only tuples of positive integral and a common surviving point
off the grid boundaries. In each slot let $k$ be the first
index in its mask sequence with transformed mesh $<r/128$,
or the sequence length if none. Replace the first $k$
multipliers by $b$. For $F_T$ the original slot without its
scalar, one has
\begin{equation}\label{log31:cross}
                         b^k\lesssim_d\avg_J F_T.
\end{equation}
Indeed $J$ contains the cube of radius $9r$ in the maximum
norm about the common point. Each transverse interval in the
slot contributes length at least $r$ there. At a crossing take
the surviving preceding cell, or the whole horizontal interval
if $k=1$. Its length is at least $r/128$. If its length is at
most $r$, use the whole cell and mass balance for all subsequent
tests. If longer, take a segment of length $r$ in this cell
inside the enlarged cube. Complete pairs of crossing children
occupy at least $r-4r/128$ there. Each pair retains at least
one child, and all later tests have comparable normalized mass
in that child. These estimates give at least a constant times
$r b^{k-1}$ in the horizontal integral. Without a crossing use
the last surviving cell of length at least $r/128$ directly.

Replace further multipliers by $b$ as specified below, keeping
only positions separated as in \eqref{log31:prod} at each step.
After factoring out all scalars the remaining tuple integral is
at most $2r^d$. Indeed remove kept masks in reverse global order.
At a used step each active slot has already crossed on an earlier
mesh, so $\sigma L_*<r/128$. The remaining factors at this step
use only earlier masks and the interval indicators in all $n$
positions, including any slots from later stages. Thus the test
applies at every removal. The horizontal errors sum to at most
$\sum_{p\ge1}2^{-p}r/128$. The bare horizontal intersection has length
at most $r$, and the transverse intersection has volume at most
$r^{d-1}$.

\smallskip\noindent\emph{Private masks.}
For an integer $a\ge0$ with $a<M$ in every stage present put
$f_T=B\ind_{T(X_{i,>a})\times Q'_T}$, using the stage's own $B$.
Prune by \eqref{log31:prune} for $H=\sum_T\omega_T f_T$
with $A\lesssim b^a$ by balance. On this one selection
simultaneously for all allowed orders,
\begin{equation}\label{log31:priv}
 \left\|\sum_{\rm retained}\omega_T f_T\right\|_n
           \lesssim_d(b^a+n)|U|^{1/n}.
\end{equation}
The initial scalar is $b^a$. At every private step after crossing
visit the participating slots in order, omitting the multiplier
if its map is at distance less than $r_{h-1}/16$ in $\Delta$ from a previously
kept map at this step. All participating slots have the same
stage and row, and $h\ge2$. This ensures the required separation
since $\sigma\le\rho_{i,h-1}$. With $c\ge1$ omissions the last
one has index $h\ge a+k+c$. The extracted scalar $b^{a+k+c}$
is thus at most $b C(T,T')$ for an earlier partner. With none,
use \eqref{log31:cross} to bound the scalar by
$C_d\avg_J f_T$. The first slot costs $b^{a+1}$ since it
crosses immediately and has no predecessor. Sum backwards,
bounding each later slot by the sum of these two alternatives
over all possible preceding partners. This costs $O_d(b^a+n)$
by \eqref{log31:prune} at the first map and \eqref{log31:charge}.
The first sum uses $\sum\omega_{T_1}r^d\le|U|$. In all, the
moment is at most $n C_d^n b^a |U|(b^a+n)^{n-1}$. Taking roots
gives \eqref{log31:priv}.

\smallskip\noindent\emph{One common column.}
Fix one stage of the first family and one column $j$, and
use only that stage in forming $U$ and the weights.
Write $\ell=\ell_j$, $a_i=a_{ij}$,
$\rho_*=\min_i\rho_{i,D}$ and
$f_T=B\ind_{T(Y_j\cap X_{i,>a_i})\times Q'_T}$.
Omitting $S_h$ only enlarges the column piece. We show, at a
cost of at most $3|U|/8$ in weighted volume, that a single
selection for this column satisfies, for all $3\le n\le n_*$,
\begin{equation}\label{log31:column}
 \left\|\sum_{\rm retained}\omega_T f_T\right\|_n
                  \lesssim_d n b^{-\ell/(6n)}|U|^{1/n}.
\end{equation}

For each fixed scale and translation bin combine the rows in
normalized coordinates. Divide the horizontal parameter square
into squares of side $\lambda\rho_*/4$, cutting at the boundary.
Each row has weight $\sum\omega_T\le C_d/N$ in any one square,
by \eqref{log31:potential} at $D$ and $b^D\ge N$. If the total
weight there is $m>0$, remove entries with $d_{ij}<cNm$.
The distinct ranks of the rows give loss at most $C_dcm$.
Since $D_0\le L_T<2D_0$, choose $c>0$ so the total weighted
volume lost is at most $|U|/8$. The remaining entries satisfy
$b^{a_i}\le\ell/(cm)$. The neighborhood in the following sum
meets boundedly many such squares in boundedly many bins,
as in \eqref{log31:charge}. Thus
\begin{equation}\label{log31:rank}
 \sum_{\substack{T\ {\rm retained},\ Q'_T\cap Q'_{T'}\ne\varnothing\\
                  \Delta(T,T')<\lambda\rho_*/16}}
                   \omega_T b^{a_i}\lesssim_d\ell .
\end{equation}
Prune twice more by \eqref{log31:prune}, for the original sums
$H=\sum\omega_T f_T$ and $H_0=\sum\omega_T\ind_{I_T}$
with $A\lesssim N\ell b^{-\ell}$ and $A=1$, respectively.
Indeed $\int f_T\lesssim L_T^d b^{a_i-\ell}$ by balance.
These tests and the rank deletion are independent of $n$.

Each slot has scalar $b^{a_i-\ell}$ and uses the $\ell$ common
masks of $Y_j$, then the private masks after $a_i$. Make the
private omissions after crossing as before. The following cases
exhaust the slots.
\begin{enumerate}
\item With $c'\ge1$ private omissions extract all common masks.
The scalar $b^{a_i+(k-\ell)_++c'}$ is paid within a factor $b$
by the charge to the last private partner, as that omission has
level at least $a_i+(k-\ell)_++c'$.
\item With no private omission and $k\ge\ell/2$ extract all
common masks. The scalar $b^{a_i+(k-\ell)_+}$ is bounded by
$C_d b^{\ell/2}\avg_J f_T$ by \eqref{log31:cross}.
\item Process the remaining slots in order. Make a slot a
representative unless its distance is less than $\lambda\rho_*/16$ from a
preceding representative in $\Delta$. Each representative
retains all common masks after crossing, so its scalar is
$b^{a_i+k-\ell}\le b^{-\ell/3}$ by \eqref{log31:gaps}.
A nearby slot extracts all common masks, at cost $b^{a_i}$.
\end{enumerate}
All kept positions are separated at their step, since each
column grid follows all the private grids at level $D$.
The first slot is a representative since $k=1<\ell/2$ and
it has no possible earlier partner. In case (1) a partner
is needed only at the last omitted private level $h$.
Here $h\ge a_i+1\ge2$. The charge contains $b^{h-1}$ by
the strict inequality in the omission rule. In case (2),
$\ell-k\le\ell/2$ when $k\le\ell$, and there is no loss when
$k>\ell$. These comparisons hold even for repeated labels.

Fix the four slot types with $R$ representatives and sum from
the last slot backwards. In case (1) use \eqref{log31:charge}
over at most $n$ partners. Case (2) costs
$O_d(b^{\ell/2}\avg_JH)=O_d(1)$ by \eqref{log31:gaps}.
A representative after the first costs $O_d(b^{-\ell/3}\avg_JH_0)$,
since $\avg_J\ind_{I_T}\ge20^{-d}$ whenever $I_T$ meets the
first cube and $L_T\ge r$. A nearby slot costs $O_d(R\ell)$
by \eqref{log31:rank} summed over preceding representatives.
Only these preceding labels are needed in each upper bound,
so no dependence on later choices enters the summation.
Sum the first slot using $\sum\omega_{T_1}r^d\le |U|$.
Counting the at most $4^n$ patterns gives a moment bound
\[
 nC_d^n |U|\max_{1\le R\le n}
              b^{-R\ell/3}(1+n+R\ell)^{n-R}.
\]
After taking roots put $u=R\ell/n$. Since $R\ge1$,
\[
 b^{-R\ell/(3n)}(1+n+R\ell)^{1-R/n}
 \le n b^{-\ell/(6n)} (2+u)b^{-u/6}
 \lesssim n b^{-\ell/(6n)} .
\]
Together with $n^{1/n}\le2$ this proves \eqref{log31:column}.
The rank deletion can depend on the column. The estimate
does not give one selection for all columns.
For clarity, if $H_j$ denotes the sum on this selection, then
for $\gamma>0$ sufficiently small depending only on $d$,
\[
 \int\sum_{n=3}^{n_*}\frac{(\gamma H_j)^n}{n!}
       \le b^{-\ell/6}|U|.
\]
Indeed $n!\ge(n/e)^n$ and \eqref{log31:column} bound the
integral by $b^{-\ell/6}|U|\sum_{n\ge3}(\gamma e C_d)^n$.
No assertion about orders beyond $n_*$ is used.

\subsection{Halo estimates}
Fix $t>1$, a measurable input $E$ of finite positive volume and
put
\[
 L=1+\log_b t,\qquad a=\lfloor\log_b L\rfloor,\qquad
 n=\lceil L\rceil+2 .
\]
A successful region satisfies
$B|E\cap(TG_i\times Q'_T)|>c_0 L_T^d/t$ by
\eqref{log31:mass}, with absolute $c_0>0$. All stages with
$B\le20bL$ together cost $O_d(tL|E|)$ by the enclosing cube
weak estimate. On all remaining stages $M>a$ and $n\le n_*$.
Treat the families separately. Columns of length $>2L$ contribute
less than $c_0 L_T^d/(2t)$ in total. Indeed their normalized
mass is bounded by
$C\sum_{\ell>2L,\ \ell\ge\ell_{\min}}\ell b^{-\ell}
\le C b^{-L}\sum_{\ell\ge\ell_{\min}}\ell b^{-\ell/2}$,
and we take $\ell_{\min}$ sufficiently large.
The private part and all pieces with $a_{ij}\le a$ are covered
by $X_{i,>a}$. In the first family at most one column over all
stages has $\ell_j\le2L$ and some $a_{ij}>a$. Any earlier
column than the last with $\ell_j\le2L$ has $N\ell_j<L$
by the gap. In the second family $\ell_1\le2L$ already implies
$B\le b\ell_1\le2bL$.

Separate the exceptional stage, if present, from the other
remaining stages. On a finite list of successful regions of
either group, form its own $U$ and weights. Take the private
majorant of \eqref{log31:priv} and on the exceptional stage
add the column majorant of \eqref{log31:column}, denoting the
result by $g_T$. The preceding decomposition gives
$\int_E g_T>c_0L_T^d/(2t)$ for every label. Use the intersection
of the two selections on the original weights, which retains at
least half the weighted volume. Nonnegativity preserves both
bounds. Since $b^a\le L$ and $n\lesssim L$, H\"older gives
\[
 \frac{c_0|U|}{4t}
 \le\int_E\sum_{\rm retained}\omega_Tg_T
 \lesssim_d L |U|^{1/n}|E|^{1-1/n}.
\]
Thus $|U|\lesssim_d tL |E|$ since $(tL)^{1/(n-1)}$ stays
bounded. Exhausting open unions proves the upper estimate and
hence density by Section~\ref{art:one}.

For the lower estimate let $\rho$ be the last column mesh of a
stage. Each open $\rho$-neighborhood $E_j^+$ of $E_j$ has length
at most $3|E_j|$ by the grid. For $x\in P_i$ choose
$z\in X_{i,>0}$ within $\rho$ of $x$. Indeed a column-grid cell
in $P_i$ with $x$ in its closure has descendants surviving
the later private tests by balance. Then $x\in x-z+G_i$, and
every translated column piece lies in its respective $E_j^+$.
In the second family $P_1=(0,1)$, $\ell_1=2k$ and
$b^{a_{11}}\asymp2k$. Testing $E_1^+\times(0,1)^{d-1}$
at scale one gives $\Phi(t_k)\gtrsim b^{2k}$ for
$t_k=C b^{2k}/(2k)$ by \eqref{log31:mass}, with $C$ large
for strict success. Since $t_{k+1}/t_k$ is bounded and
$\log t_k\asymp k$, monotonicity fills the gaps. Use
$\Phi(t)\ge t$ on the initial range.

\subsection{One divergent native input}
Write $A(v)=v(1+\log^+ v)$, $A(0)=0$.
In the first family put
\[
 g_N=\sum_{j=1}^N h_j\ind_{E_j^+},\qquad
                    h_j=(N\ell_j|E_j|)^{-1}.
\]
By \eqref{log31:gaps} and \eqref{log31:mass} the heights at
least double successively for sufficiently large initial lengths,
and $1+\log^+h_j\lesssim\ell_j$. Bounding the sum by twice
its largest contributing height gives
$\int_\R A(g_N)\lesssim\sum_j|E_j|h_j\ell_j=1$.
Yet at every $x\in P_i$ the preceding translate satisfies
\[
 \avg_{x-z+G_i}g_N
 \gtrsim \sum_j h_j b^{a_{ij}}|E_j|
 \gtrsim \sum_{j=1}^N \frac{1}{d_{ij}}
 =\sum_{j=1}^N\frac1j .
\]
Overlaps are allowed because $g_N$ is a sum.

For each integer $q\ge1$, choose $N$ large and multiply $g_N$
by $\theta=Cq/\log N\le1$ for averages above $q$ on
$\bigcup_iP_i$. Its cost is $O(\theta)$ since
$A(\theta v)\le\theta A(v)$. A uniform shift in $[-1,1]$
covers each point in $(0,1)$ with probability
$|\bigcup_iP_i|/2\gtrsim1$. Hence some $O(q+1)$ shifts miss a
set of length below $2^{-q}$, by independence and integration.
Take the maximum of these translated functions. Transport the
whole configuration to each tile in a uniform partition of
$(0,1)$ of mesh less than $1/(10q)$, keeping its full support
even outside the tile. The maximum over tiles, denoted by $F_q$,
is supported in $(-1,2)$. The total cost is
$O((q+1)q/\log N)$ by scaling and summing, so choose $N$ to
make it at most $2^{-q}$. The missed set has measure at most
$2^{-q}$ and the successful horizontal scales are below $1/(10q)$.

Let $Z$ be the set of points of $(0,1)$ missed infinitely often,
together with $0$ and $1$. It is null since for each $k$ the
infinitely missed set has measure at most $\sum_{q\ge k}2^{-q}$.
Choose
open $O_q\subset(-1,2)$ containing $Z$ with $A(q)|O_q|\le2^{-q}$.
Then $F=\sup_q\max(F_q,q\ind_{O_q})$ has finite $A$-integral
by monotone convergence of finite maxima. Redefine it on its
null set of infinities. Off $Z$ in $(0,1)$ all sufficiently
late tests work. At each point of $Z$ arbitrarily small copies
in $O_q$ give averages at least $q$. Finally set
$f(x)=F(x_1)\ind_{(-1,2)^{d-1}}(x')$. For every observer in the closed unit cube,
center the transverse cube at its transverse coordinates with side
equal to the horizontal scale. At sufficiently small scales it lies inside $(-1,2)^{d-1}$,
so the averages agree and the diameters tend to zero.
This proves Theorem~\ref{log31:main}.\qed

\section{Scope of the estimates}
Proposition~\ref{cost36:outer} distinguishes two orders of
limits for a fixed finite list. One can impose a height bound,
pass to the limiting sets and then remove the bound. Removing
it first may preserve constraints from overlaps of arbitrarily
small volume. Their effect on the optimum is determined by
whether a single original maximizing vector satisfies all the
surviving constraints. The list length remains fixed in this
calculation. The family test in Theorem~\ref{au:ordinary}
requires a common lower bound over lists of every length.

For centered balls Theorem~\ref{xxi:cent} gives a uniform estimate
for each fixed exponential base, while Theorem~\ref{xxi:cut}
requires a base growing with dimension. This leaves the
dimension-free problem open.

Theorem~\ref{au:ordinary} tests ordinary differentiation on the
native class. The exponential example has unbounded supremal
averages at each prescribed small diameter for one input in
all finite powers, yet averaging over anchors gives weak type
$(1,1)$. Corollary~\ref{cut:prob27} shows how probability and
mean limits themselves can differ under translation invariance.
These conclusions concern ordinary Lebesgue averages.
The signed Denjoy--Khinchin theory in \cite{DKpaper} uses
a different integrability hypothesis.

\section*{Acknowledgments}
The author conceived the research and devised its mathematical
framework. AI tools were used to assist with mathematical
deductions and manuscript preparation.

\end{document}